\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,left=29mm,right=29mm,top=24mm,bottom=22.5mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,booktabs,graphicx,float,microtype}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
\fi
\AtBeginDocument{\lefthyphenmin=2\relax\righthyphenmin=3\relax}
\hypersetup{pdftitle={Quadratic values in cuboctahedral circle packings},pdfauthor={Kika Zen-U Hotta}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\operatorname N}

\newcommand{\OO}{\mathcal O}
\newcommand{\Pa}{\mathcal P}
\newcommand{\Bset}{\mathcal B}
\newcommand{\Cgrp}{\mathcal C}
\newcommand{\dd}{\mathrm d}
\newcommand{\seed}{\mathcal V}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\sqr}{\sqrt{-6}}

\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\area}{area}
\numberwithin{equation}{section}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Quadratic values in cuboctahedral circle packings]{Quadratic values in cuboctahedral circle packings}
\author{Kika Zen-U Hotta}
\date{December 20, 2026}
\dedicatory{\normalfont\footnotesize
  \href{https://www.researchgate.net/publication/419619307}{ResearchGate preprint}%
  \enspace\textperiodcentered\enspace
  \href{https://doi.org/10.13140/RG.2.2.20018.85444}{DOI 10.13140/RG.2.2.20018.85444}\\[2pt]
  ResearchGate record updated and
  \href{https://api.datacite.org/dois/10.13140/RG.2.2.20018.85444}{DOI registered}
  on December~20, 2026, at 13:58:09~UTC}
\begin{document}
\begin{abstract}
Let \(t\) be the initial curvature of a vertex orbit in a primitive integral cuboctahedral circle packing. Let \(f\) be a quadratic polynomial with integer coefficients and positive leading coefficient. Fix an arithmetic progression of arguments. Infinitely many values of \(f\) on this progression occur in the orbit if and only if at least one is congruent to \(t\) modulo \(6\) when \(t\) is even, or modulo \(12\) when \(t\) is odd. In particular, every such packing contains infinitely many curvatures of the form \(cn^2\) for each positive integer \(c\).

When this condition holds, we can restrict the count to circles in the orbit tangent to one fixed circle. For every \(\epsilon>0\) and all sufficiently large \(Y\), we obtain at least \(c_\epsilon\sqrt Y/(\log Y)^{\log 2+\epsilon}\) distinct positive values up to \(Y\), each with multiplicity at least \((\log Y)^{\log 2-\epsilon}\). The proof for square families reverses a Jacobi symbol by changing a tangent pair while preserving both labels and the curvatures modulo~\(24\).

We also give a uniform lower bound for admissible omissions. If the exterior curvature is \(-K\) and \(\delta\) is the critical exponent of the reflection group, every bounded primitive integral cuboctahedral packing with sufficiently large \(K\) omits a positive proportion of the admissible integers in an interval at height \(K^{\delta/(\delta-1)}\).
\end{abstract}
\maketitle
\vspace{-10pt}
\raggedbottom
\section{Introduction}
An integral circle packing can miss an entire family of squares even when every congruence test allows infinitely many members of the family. Haag, Kertzer, Rickards and Stange proved this phenomenon for square multiples in Apollonian packings \cite{HKRS}. Shi, Shi, Whitehead, Williams-Tracy and Zhang found quadratic obstructions in four other types of packings \cite{Shi}. They singled out the cuboctahedral case as difficult because two tangent curvatures can both be divisible by powers of \(2\).

We show that in the cuboctahedral case the even--even edges allow a change of reciprocity sign. As a consequence, each vertex orbit contains infinitely many members of every square family compatible with that orbit. The same criterion works for all quadratic polynomials with positive leading coefficient, whether or not a first represented value is known.

\subsection{The orbit criterion}
The cuboctahedron gives a packing by the polyhedral construction of Kontorovich and Nakamura \cite{KN}. Its 12 vertices give 12 orbits of circles under the group \(G\) generated by the 14 face reflections. We call a signed curvature a \emph{bend} and denote its linear functional by \(B\). Primitive scale means that the integral bends have greatest common divisor one. Section~\ref{sec:model} gives the coordinates. For a seed vertex \(V\) of bend \(t=B(V)\) and any \(q\ge1\), the local image is given by
\begin{equation}\label{eq:introlocal}
 d_t=\begin{cases}6&t\text{ even},\\12&t\text{ odd},\end{cases}
 \qquad B(GV)\bmod q=\{r\bmod q:r\equiv t\bmod\gcd(q,d_t)\}.
\end{equation}
Theorem~\ref{th:local} proves the equality and gives a positive representative of size \(O_{B,\epsilon}(q^{2+\epsilon})\) in every class on the right. All logarithms are natural.

For example, the seed \((1,0,1,1)\) in \eqref{eq:Bstar} has bend \(3195\equiv3\bmod12\). Its orbit contains no squares. For \(n^2+2\), the allowed roots are exactly those prime to \(6\). The next theorem gives infinitely many such bends in each of the root classes \(1\) and \(5\bmod6\).

\newpage
\begin{theorem}[Quadratic values in a vertex orbit]\label{th:main}
Let \(B\) be a primitive integral cuboctahedral packing, bounded or a strip. Fix \(V\), \(f(s)=as^2+bs+c\in\Z[s]\) with \(a>0\), and \(s_0+M\Z\) with \(M\ge1\). The orbit \(GV\) represents infinitely many positive values of \(f\) on this progression if and only if
\begin{equation}\label{eq:compat}
 \text{there exists an integer }s\equiv s_0\pmod M
 \quad\text{with}\quad f(s)\equiv B(V)\pmod{d_t}.
\end{equation}
If \eqref{eq:compat} holds, there is a circle \(C\) of positive bend such that, for every \(\epsilon>0\) and all sufficiently large \(Y\), at least
\begin{equation}\label{eq:many}
 c_\epsilon\,\frac{\sqrt Y}{(\log Y)^{\log 2+\epsilon}}
\end{equation}
distinct positive values \(f(s)\le Y\) with \(s>0\) in the progression each occur on at least \((\log Y)^{\log 2-\epsilon}\) distinct circles in \(GV\) tangent to \(C\). Here \(c_\epsilon>0\) may depend on all the fixed data.
\end{theorem}

\begin{cor}\label{cor:nosquare}
For every integer \(c\ge1\), each primitive integral cuboctahedral packing represents infinitely many distinct bends \(cn^2\). For any specified vertex orbit and any progression of roots satisfying \eqref{eq:compat} with \(f(n)=cn^2\), the bounds of Theorem~\ref{th:main} hold in that orbit and progression.
\end{cor}
\begin{proof}
By Corollary~\ref{cor:classes} some seed has bend divisible by \(6\). Take \(n\) divisible by \(6\) and apply Theorem~\ref{th:main}. Its assertion for prescribed data applies directly.
\end{proof}

Call \(m>0\) \emph{admissible} if it is a bend modulo every positive integer, and \emph{missing} if it is admissible but never occurs. Write \(\mathcal A_B\) for the admissible set, \(\Bset_B\) for the bends, and \(r_B(m)\) for the number of circles of bend \(m\). In primitive scale the admissible integers comprise all even integers and three odd classes modulo \(12\). Thus Corollary~\ref{cor:nosquare} excludes quadratic reciprocity obstructions in the sense of \cite[Def.~2.2]{HKRS}, even after restriction to a compatible orbit and progression. The criterion also applies to any prescribed residue of the bend by splitting the parameter into progressions. It leaves open whether infinitely many isolated admissible omissions can occur in one packing.

\subsection{Methods and previous work}
For Apollonian packings, Bourgain and Fuchs \cite{BFP} proved positive density of represented curvatures, and Bourgain and Kontorovich \cite{BK} proved that almost all admissible integers are represented. Fuchs, Stange and Zhang developed an almost local-to-global theorem for more general circle orbits. In their cuboctahedral example they obtained a modulus dividing \(12\) \cite[Thm.~1.6 and \S9.1]{FSZ}. An exceptional set of density zero among integers can contain every value of a quadratic polynomial. We count on the polynomial itself. 
Rickards and Stange \cite{RS} found semigroup orbits in which reciprocity prevents squares even in the absence of congruence obstructions. The use of shifted binary forms to find prime bends goes back to Sarnak's letter \cite{Sar}. Friedlander et al.\ \cite{FFH} study which bends occur in connected components of prime circles and among their neighbors in Apollonian packings. Here a prime is used to choose the circle at which we count, while the target bend varies along a quadratic polynomial.

Our first step is to choose a single circle whose tangent form \(Q\) of determinant \(6U^2\), where \(U\) is its bend, can represent the prescribed family locally. In the square case we pass through an even--even edge twice to prescribe a Jacobi symbol (Lemma~\ref{lem:sign}). We then apply the theorem of Fuchs, Hsu, Rickards, Schindler and Stange on primes represented primitively by shifted forms \cite{FHRSS}. This makes \(U\) a prime or twice a prime. If \(f\) has nonzero discriminant, an elementary choice of \(U\) suffices.

Completing the square gives an affine quadric in three variables. At an auxiliary ramified prime we can change the local spinor class without losing primitivity. The approximation theorem of Colliot-Th\'el\`ene and Xu \cite{CTX} and the congruence count of Browning and Gorodnik \cite{BG} then allow a sieve for the two coordinates of the tangent form. To separate distinct bends from multiplicities we use moments on both sides of the first moment. This explains the occurrence of \(\log 2\) in both bounds. Section~\ref{sec:quad} proves the counting result, Section~\ref{sec:centers} constructs the centers for square families, and Section~\ref{sec:completion} completes the proof and treats common bends of two packings.

\subsection{Higher density and large gaps}
For one bounded example the assertion on squares can be made much stronger. Put
\begin{equation}\label{eq:Bstar}
 B_*(x,y,z,w)=7563w-4367x-4366y-z
\end{equation}
and denote the packing by \(\Pa_*\). Its exterior bend is \(-1170\). For all \(A>0\) and \(0<\theta<\log2\),
\[
 \#\{X<n\le2X:(n,6)=1,\ r_{B_*}(n^2)<(\log X)^\theta\}
 \ll_{A,\theta} X(\log X)^{-A}.
\]
Theorems~\ref{th:square} and~\ref{th:progressions} give the general seed hypothesis and uniform estimates in progressions. The proof switches between conjugate prime ideals, including nonprincipal ideals, at several fixed tangent circles. Bourgain and Fuchs use sums of ideal classes in a related question concerning representation by a genus \cite{BF}.

\begin{figure}[tb]
\centering
\includegraphics[width=0.46\linewidth]{figures/packing.pdf}
\caption{The bounded packing \(\Pa_*\), rescaled to exterior radius one. All positive circles of bend at most \(120\,000\) are drawn. The labels give the original bends of the 10 largest interior circles.}\label{fig:packing}
\end{figure}

For bounded primitive packings of exterior bend \(-K\), Theorem~\ref{th:uniform} gives a uniform estimate for the number of circles below a given height. It implies a positive proportion of admissible omissions at scale \(K^{\delta/(\delta-1)}\), where \(1<\delta<2\) is the critical exponent of \(G\). In some charts this scale increases by a factor \(K\). Corollary~\ref{cor:area} gives explicit smaller windows for \(K\ge17\). Theorem~\ref{th:owner} certifies individual omissions by disk containment. Section~\ref{sec:numerics} reports finite searches and states the remaining finite-exception conjecture.

\smallskip\noindent\emph{Earlier version.}
This paper supersedes the author's November 2026 preprint \cite{Hotta}. That version proved the estimate for \(\Pa_*\) and propagated a given quadratic value. It verified the existence of initial square-family representatives in a finite survey. The orbit criterion without an initial representative, its quantitative bounds, the improved bound in Theorem~\ref{th:local} and the uniform estimate in Theorem~\ref{th:uniform} are proved here.

\section{The integer model and the circles tangent to a vertex}\label{sec:model}
Write \(v=(p,w)=(x,y,z,w)\) and
\[
 \eta(v,u)=2p\cdot p'-3ww',\qquad
 \seed=\{(p,1):p\text{ is a permutation of }(\pm1,\pm1,0)\}.
\]
A unit vector \(\xi\in\R^3\) lies in the spherical disk of \(v\) when
\(\sqrt2\,p\cdot\xi\ge\sqrt3\,w\). The normalized vectors have \(\eta(v,v)=1\). For a square face take \(f=(\sigma,\ell)=(\pm e_i,1)\). For a triangular face take \(f=(\sigma,2)\) with \(\sigma\in\{\pm1\}^3\). Reflection in the dual circle gives
\begin{equation}\label{eq:reflection}
 h_f(v)=\ell w-\sigma\cdot p,\qquad R_fv=v+h_f(v)(6\sigma,4\ell).
\end{equation}
Indeed the normal \((\sigma,2\ell/3)\) has \(\eta\)-norm \(2/3\). These integral involutions preserve \(\eta\). We use the packing \(G\seed\), with the spherical orientations just specified. Its open disks are disjoint and their union is dense on the sphere by the polyhedral construction \cite[Defs.~1, 4, Lemma~5 and Figs.~2--3 of the preprint]{KN}. A spatial label is the residue \(p\bmod6\) of a vertex. The 12 labels are distinct and are fixed by \(G\), and \(w\equiv1\bmod4\) on the packing.

In a Euclidean chart the signed bend, up to a positive choice of scale, has the form
\begin{equation}\label{eq:chart}
 B(v)=3kw-A\cdot p,\qquad A=(X,Y,Z),\quad |A|^2=6k^2,\quad k>0.
\end{equation}
For a pole whose unit direction is \(P\), the formula before scaling is \(\sqrt3\,w-\sqrt2\,P\cdot p\), by stereographic projection of the boundary circle. Conversely every functional in \eqref{eq:chart} is obtained this way. If all seed bends are integers, write the time coefficient initially as \(c\). Comparing seed bends gives \(2X,2Y,2Z\in\Z\) and \(X-Y,Y-Z\in\Z\), whence \(c\in\Z\). The identity \(8c^2=3((2X)^2+(2Y)^2+(2Z)^2)\) excludes three odd summands modulo 8. Thus \(A\) is integral, \(3\mid c\) and \(k=c/3\) is integral. After division by the gcd of the four coefficients the scale is primitive. Indeed a prime \(p\ge5\) dividing all bends would divide \(X,Y,Z,k\) by seed differences. At 3 the same conclusion follows from the cone equation once \(3\mid X,Y,Z\). At 2 that equation first gives \(k\) odd in primitive coefficient scale, then modulo 8 it gives two odd coefficients and one congruent to \(2\bmod4\), producing odd as well as even bends. Also all three spatial coefficients are nonzero modulo 3. Integral changes by \(G\) or signed coordinate permutations preserve primitive scale.

We will use monotonicity of the reflection words in two computations below. At a seed every face height is nonnegative. For distinct faces the integer \(c_{fg}=4\ell_f\ell_g-6\sigma_f\cdot\sigma_g\) is at least two, as follows from the two lists of faces. A reflection in \(f\) changes its own height to \(-h_f\) and adds \(c_{fg}h_f\) to each other height. After a nonnegative step of height \(h\), the other heights are at least \(h\), by induction even for the previously used face. Every word with consecutive repetitions cancelled therefore has nonnegative successive heights. A zero step fixes its vector. The bend increment at each step is
\begin{equation}\label{eq:deltaB}
 6h_f(v)(2k\ell-A\cdot\sigma).
\end{equation}

\subsection{Four cusps and a norm form}
In computations at a vertex we use \(A_0=(1,0,1,1)\), with \(A_1=(1,1,0,1)\) as a marked neighbor. For coprime \(r,s\) put \(e=\gcd(r,6)>0\) and
\begin{equation}\label{eq:W}
 W(r,s)=
 \begin{pmatrix}
 2r^2-6rs+6s^2\\ r^2-6rs+6s^2\\
 r^2-6rs+12s^2\\ 2r^2-8rs+12s^2
 \end{pmatrix}.
\end{equation}
The tangent circles at \(A_0\) are \(W(r,s)/e-A_0\), parametrized by \((r:s)\in\mathbb P^1(\Q)\) without repetition. Here \((1:0)\) marks \(A_1\).

For details, the four faces through \(A_0\) act on the parameter by the integral projective transformations
\[
 -z,\quad 6-z,\quad z/(z-1),\quad (5z-12)/(2z-5).
\]
Substitution in \eqref{eq:W} gives these four actions for \(T_{+++},S_x^+,S_z^+,T_{+-+}\), respectively. Let \(\mathcal H\) be the group they generate on the parameter. Each matrix has determinant \(-1\) and upper right entry divisible by 6. Thus each preserves primitivity and \(e=\gcd(r,6)\).

Here is a direct reduction of the cusps. For \(s>0\), compositions of the first two maps bring \(r/s\) into \([0,3]\). If \(0<r/s<2\), the third map reduces the denominator to \(|r-s|<s\). If \(2<r/s<3\), the fourth reduces it to \(|2r-5s|<s\). A zero denominator gives \(\infty\). Hence the terminal cusps are \(\infty,2,3,0\), of respective weights \(1,2,3,6\). They give precisely the four seed neighbors in \eqref{eq:W}.

In fact the orientation-preserving subgroup \(\mathcal H^+\) equals
\(\Gamma^0(6)=\{g\in\PSL_2(\Z):6\mid g_{12}\}\).
The matrix condition gives one inclusion. For \(g\in\Gamma^0(6)\), the cusp \(g\infty\) has weight one, so some \(h\in\mathcal H\) sends it to \(\infty\). Composing on the left with \(z\mapsto-z\) if necessary, take \(h\in\mathcal H^+\). Then \(hg\) is a translation by a multiple of 6, generated by the first two maps. Thus \(g\in\mathcal H^+\). Reduction at 2 and 3 gives index \((2+1)(3+1)=12\). In particular this proves directly the containment of \(\Gamma(6)\) discussed in \cite[\S9.1]{FSZ}.

The vector \(W(r,s)\) is null and orthogonal to \(A_0\). Its first entry minus its second is \(r^2\), its third minus its second is \(6s^2\), and its first plus its third minus three times its second is \(6rs\). These three linear forms \(U,V,T\) identify the null conic in \(A_0^\perp\) projectively with \(T^2=6UV\), as is checked from \(\eta\). They recover its rational points from \((r:s)\). The common divisor of all entries is \(e\), since it divides \(\gcd(r^2,6s^2)=e\) for coprime \(r,s\), and each entry is divisible by \(e\). Consequently every rational future null ray in \(A_0^\perp\) has primitive generator \(A_0+Z_0\) for a unique actual tangent disk \(Z_0\). Conversely any actual tangent gives such a ray, and two distinct oriented disks on the same side of a boundary cannot touch it at the same point. This proves the parametrization. Any ordered tangent pair can now be put in the position \((A_0,A_1)\) by a packing reflection word and a signed coordinate permutation. In particular every actual neighbor of an odd circle is even, as the four odd seed labels have no common edge with each other.

Write \(a=B(A_0)\), \(b=B(A_1)\), \(N=a+b\). In the marked coordinates the tangent bend is \(Q_a(r,s)/e-a\), where
\begin{equation}\label{eq:form}
 \begin{split}
 Q_a(r,s)&=Nr^2+2hrs+Hs^2,\\
 N&=6k-2X-Y-Z,\qquad h=3(X+Y+Z-4k),\\
 H&=6(6k-X-Y-2Z),\qquad NH-h^2=6a^2 .
 \end{split}
\end{equation}
This is \(B(W(r,s))\). In particular \(6\mid h,H\) in primitive scale. The leading coefficient is nonnegative since the future null cone pairs nonpositively with a future null pole. It vanishes only when the pole is the tangency of the two marked circles, in which case both are lines. For \(a\ne0\) the form is positive definite. Trading the marked ends interchanges \(Y,Z\) and preserves \(N,h\).

\smallskip\noindent\textbf{Notation.}
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning in the indicated context\\
\midrule
\(B,\ \mathcal A_B,\ r_B(n)\)&Curvature functional, admissible set, and number of circles of bend \(n\)\\
\(O,\ -K,\ k\)&Exterior circle, its signed bend, and the coefficient of \(3w\) in \(B\)\\
\(Q_a,\ N,h,H\)&Tangent form at bend \(a\) and its three coefficients in \eqref{eq:form}\\
\(e=\gcd(r,6)\)&Weight of a primitive cusp column \((r,s)\)\\
\(F=\Q(\sqrt{-6}),\ \Cgrp_a\)&Quadratic field and ring class group of conductor \(a\)\\
\(\delta\)&Critical exponent of the cuboctahedral reflection group\\
\bottomrule
\end{tabular}
\end{center}

\section{Local residues with a bounded representative}\label{sec:local}
\begin{theorem}\label{th:local}
In primitive scale \eqref{eq:introlocal} holds, also when \(t\le0\). Each permitted residue has a positive representative in the specified vertex orbit of size
\[
 \ll_{B,\epsilon} q^{2+\epsilon}.
\]
There are infinitely many positive representatives in each such residue, including \(\gg_{B,q}\sqrt{Y}\) distinct bends up to \(Y\) for all sufficiently large \(Y\).
\end{theorem}
\begin{proof}
The increment \eqref{eq:deltaB} gives invariance modulo 6. An odd vertex has zeros mod 2 on the even-coefficient axis, so \(p\equiv A\bmod2\). Put \(s=A\cdot\sigma\bmod2\). The increment divided by 6 is \(s(\ell-s)\bmod2\). This vanishes for square faces, and \(s=0\) on triangular faces. Hence odd labels preserve the bend modulo 12.

It suffices by the ordinary Chinese remainder theorem to target an integer \(n\equiv t\bmod d_t\) at an arbitrary modulus \(q\). We first arrange \(B(V)\equiv n\bmod24\), retaining the original vertex orbit. At an odd seed, reflection in the square face opposite either nonzero coordinate adds 12 modulo 24. At an even seed the missing axis \(i\) has odd coefficient. Its two square reflections add \(6(2k\mp A_i)\), giving the two odd residues modulo 4 after division by 6. Reflection opposite the nonzero odd-coefficient axis adds 12 modulo 24. Including the original seed gives all four lifts. Move the whole seed configuration by the chosen reflection and pull the functional back. Denote the new initial bend by \(t'\).

Of the two neighbors obtained by using the missing axis with opposite signs and retaining a suitable nonzero coordinate, both have parity opposite to \(t'\). At an odd seed either nonzero coordinate can be retained. At an even seed retain the odd-coefficient axis. Their bends differ by twice a coefficient nonzero modulo 3. We may therefore mark a neighbor of bend \(b_0\) with \(\gcd(t'+b_0,6)=1\). In particular \(t'+b_0>0\).
We need an auxiliary neighbor of bend \(a=Q_{t'}(u,v)-t'\) such that
\begin{equation}\label{eq:aux}
 (u,v)=1,\quad (u,6)=1,\quad a>2|t'|+1,\quad
 a(a+n)\not\equiv0\pmod p \quad(p\ge5,\ p\mid q).
\end{equation}
We record a local fact valid for any marked form in \eqref{eq:form}. At \(p\ge5\) the form is nondegenerate if the center bend is a unit, so it represents all nonzero residues by the finite-field norm map or the split product. If \(p\mid t'\), it has rank one. Indeed simultaneous vanishing of \(t',N,h\) forces \((X,Y,Z)=(2k,k,k)\bmod p\), so \(H=6k\bmod p\) is nonzero by primitivity.

\smallskip\noindent\emph{A small auxiliary neighbor.}
We show that one can take \(a\ll_{B,\lambda} q^{2\lambda}\) for any \(\lambda>0\). Instead of specifying a column at every prime of \(q\), fix its second entry first. Treat \(5\) and the primes \(p\ge5\) dividing \(N=t'+b_0\), whether or not they divide \(q\). Choose \(v\) a unit at each. We must avoid the values \(t'\) and \(t'-n\) of \(Q_{t'}(u,v)\) modulo \(p\). If \(p\nmid N\) this excludes at most four residues of \(u\). If \(p\mid N\) and \(p\nmid h\), the form is linear in \(u\) with nonzero slope modulo \(p\). If \(p\mid N,h\), then \(p\mid t'\) and \(H\) is a unit. Choose \(v\) so that \(Hv^2\ne-n\bmod p\), possible even at \(5\).

Fix a positive lift of \(v\) with \(6\mid v\) by the Chinese remainder theorem. Its size is bounded in terms of \(B\) since the list of initial frames is finite. Any other prime \(p\ge5\) dividing \(v\) satisfies \(p\ge7\) and \(p\nmid N\). At these primes exclude \(u=0\) in addition to the at most four forbidden residues. Combine the choices of \(u\) with \(u\equiv1\bmod6\) into one progression of bounded modulus.

At each remaining prime \(p\ge5\) of \(q\), at most four classes of the progression index are forbidden. If there are \(j\) such primes, inclusion--exclusion in a block of length \(L\) gives at least \(L\,3^{-j}-5^j\) choices, since \(p\ge7\). Take \(L=1+15^j\ll_\lambda q^\lambda\), using the elementary bound \(15^{\omega(q)}\ll_\lambda q^\lambda\). Starting at a sufficiently large bounded index proves \eqref{eq:aux} and the asserted estimate for \(a\). Positivity of \(N\) suffices even for \(t'=0\).

\smallskip\noindent\emph{The final column.}
For later use, any primitive residue column modulo \(D\) (its entries have no common prime factor dividing \(D\)) lifts to a primitive integral column. Choose the second entry \(s\) in \([1,D]\). In \(r=r_0+Dj\), each prime dividing \(s\) outside \(D\) forbids one residue of \(j\). Inclusion--exclusion in a block of length \(L\) gives at least \(L2^{-\omega(s)}-2^{\omega(s)}\) choices. Thus for fixed \(c_0>0\) one can achieve \(c_0D\le r\ll_{c_0,\lambda}D^{1+\lambda}\), and arbitrarily large lifts are possible by adding multiples of \(Ds\).

Use the auxiliary circle of bend \(a\) as center and the circle of bend \(t'\) as its marked neighbor. The new \(N=a+t'\) is a unit at 2 and 3. At those primes \((a+n)/(a+t')\) is \(1\bmod8\) and \(1\bmod3\), respectively, hence is a square in the respective unit groups. Use a multiple of \((1,0)\) with scalar this square root. At every \(p\ge5\) dividing \(q\), the determinant \(6a^2\) and target \(a+n\) are units. A nonzero solution over \(\F_p\) is smooth and lifts to the required prime power. Combining the columns, including the unit-first-entry conditions at 2 and 3, gives a class modulo \(\operatorname{lcm}(6,q)\). The lift just proved provides a primitive pair \((r,s)\) with \(\gcd(r,6)=1\). The weight-one cusp belongs to the original vertex orbit, so it gives the desired circle.

For the bound, before choosing the last column substitute \(r\mapsto r+6js\) to arrange \(|h|\le3N\). This fixes the marked cusp and gives \(H=(6a^2+h^2)/N\ll a\), because \(a>2|t'|+1\). Choose \(r\) sufficiently large compared with \(s\) in the last lift. Then \(0<Q_a(r,s)-a\ll a q^{2+2\lambda}\). Taking \(4\lambda\le\epsilon\) proves the assertion. Adding arbitrary multiples of \(6q|s|\) to \(r\) now preserves primitivity, weight and bend residue. Positive values on this quadratic progression are eventually distinct and their count up to \(Y\) is \(\gg_{B,q}\sqrt Y\).
\end{proof}

\begin{cor}\label{cor:classes}
In each primitive packing every positive even integer is admissible. The admissible odd classes modulo 12 are either \(\{1,3,5\}\) or \(\{7,9,11\}\). The least period of the full admissible set is 12. At integral content \(g\), the full admissible set is \(g\mathcal A_{\rm prim}\) and has least period \(12g\). For the orbit starting at \(gt\), its residues modulo \(q\) are precisely \(c\equiv gt\bmod\gcd(q,g d_t)\).
\end{cor}
\begin{proof}
The four odd starting bends are \(3k\pm U\pm V\), where \(U,V\) are the two odd spatial coefficients. Exactly one of \(U+V\) and \(U-V\) is divisible by 3, since \(U,V\) are both units modulo 3. Within each pair \(3k\pm(U\pm V)\) the residues modulo 4 coincide, and the two pairs differ there by two. This gives the two alternatives. The even bends involving an odd and the even coefficient take all three values modulo 3. Equation~\eqref{eq:introlocal} gives sufficiency. Neither omitted triple modulo 12 is invariant under a nonzero translation. On scaling by \(g\), the image of a single class \(t+d_t\Z\) under multiplication by \(g\) gives the stated congruence at any modulus. Every period of the full scaled set is a multiple of \(g\), and division by \(g\) reduces minimality to the primitive case.
\end{proof}

\section{Primitive columns on an affine quadric}\label{sec:quad}

Fix a circle of positive bend \(U\) and a marked neighbor. We use the form \(Q_U(x,y)=Nx^2+2hxy+Hy^2\) of \eqref{eq:form} throughout this section, with \(N>0\). A fixed weight \(e\mid6\) determines the target vertex orbit. The equation to be solved is
\begin{equation}\label{eq:target}
 Q_U(x,y)=e\bigl(U+f(s)\bigr),\qquad (x,y)=1,\quad (x,6)=e,\quad
 s\equiv s_0\pmod M .
\end{equation}
A local solution at a prime \(\ell\) has all entries in \(\Z_\ell\), with at least one of \(x,y\) a unit. At \(\ell=2,3\) require \(x\equiv0\bmod\ell\) precisely when \(\ell\mid e\). The progression means \(s\in s_0+M\Z_\ell\).

\begin{prop}[A fixed center]\label{prop:quad}
Write \(\Delta=b^2-4ac\) and \(D=4aU-\Delta\). Suppose \(D>0\) and \eqref{eq:target} has local solutions at every prime. Suppose further that some prime \(P\nmid6aeM\) satisfies \(v_P(D)=1\). If \(P\mid U\), require a local solution at \(P\) with \(2as+b\) a unit.
Then the distinct values and multiplicities in Theorem~\ref{th:main} are attained at this center and weight. One may impose additional congruences at finitely many primes other than \(P\) if the specified local solutions satisfy them.
\end{prop}

We prove the proposition in three steps. Throughout, implicit constants may depend on the fixed form, polynomial and local conditions.

\subsection{The integral obstruction}
Put \(z=2as+b\). Completing the square gives the affine surface
\begin{equation}\label{eq:surface}
 \mathcal X:\quad q(x,y,z)=4aQ_U(x,y)-e z^2=eD,\qquad
 z\equiv2as_0+b\pmod{2aM}.
\end{equation}
Here \(\mathcal X\) denotes the equation alone. We impose the displayed congruence and all prescribed conditions on its points. The change of variable identifies \(s_0+M\Z_\ell\) with the indicated local class even when \(\ell\mid2a\). The form \(q\) has signature \((2,1)\). Since \(\det Q_U=6U^2\), we have \(-eD\det q=(4aeU)^2\,6D\). Thus \(E=\Q(\sqrt{6D})\) is real quadratic and ramified at \(P\).

\begin{lemma}\label{lem:class}
One may choose an integral adelic solution with the stated local conditions that can be approximated arbitrarily closely at any finite set of finite places by integral points of \(\mathcal X\).
\end{lemma}
\begin{proof}
The local solutions and a real point give a rational point by Hasse--Minkowski applied to \(q\perp\langle-eD\rangle\). Indeed, an isotropic vector with last coordinate zero would make \(q\) itself isotropic, in which case \(q\) contains a hyperbolic plane. Fix a rational point \(v_0\). Apply Colliot-Th\'el\`ene and Xu \cite[Thm.~6.3(iii) and the ensuing computation]{CTX} to \(q\) and \(\langle eD\rangle\). Their dimensions differ by two and the associated quadratic algebra is \(E\). At each place \(\nu\), take a proper isometry sending \(v_0\) to the local point. The local term is the image of its spinor norm modulo norms from \(E\otimes\Q_\nu\) under the local Artin map. If the sum in \(\Z/2\Z\) vanishes, the last assertion of that theorem gives approximation off the real place, since \(q\) is isotropic over \(\R\).

We can reverse the term at \(P\). If \(P\nmid U\), the reduced form is nondegenerate. The valuation \(v_P(eD)=1\) rules out the zero vector modulo \(P\), and if \(x,y\) both vanished then \(z\) would vanish as well. If \(P\mid U\), the reduced binary form has rank one by the proof of Theorem~\ref{th:local}. The reduced ternary form has rank two. By hypothesis the chosen point reduces to an isotropic vector outside the radical. Every such vector has both \(z\ne0\) and \((x,y)\ne(0,0)\) over \(\F_P\), by the rank-one description.

In either case choose an integral plane with nonsingular reduction. It represents every nonzero residue over \(\F_P\). Take integral lifts of two vectors with respective norms a square unit and a nonsquare unit. Reflections in these vectors preserve the lattice over \(\Z_P\), and their product is a proper isometry with nonsquare unit spinor norm. Such a unit cannot be a norm from the ramified quadratic extension at this odd prime, since norms of units reduce to squares. The isometry preserves nonvanishing outside the radical. Hence it preserves the required primitivity, and no progression or weight condition is imposed at \(P\). Using the isometry if necessary gives the desired tuple.
\end{proof}

\subsection{The sieve for the first two coordinates}
An integral point from Lemma~\ref{lem:class} need only have primitive first two coordinates at a prescribed finite set of primes. We must control the other primes as the point varies. Cao and Huang study this geometric sieve for general open subsets of affine quadrics \cite{CH}. Their ternary result \cite[Thm.~1.5 of the preprint]{CH} assumes that the form is anisotropic over \(\Q\), as does the ternary case of the result off a finite place in \cite[Thm.~1.4]{CHZ}. Here the stabilizer is anisotropic over \(\Q\), but the ternary form need not be. For the particular excluded set \(x=y=0\) the large primes admit a direct estimate.

\begin{lemma}\label{lem:primitive}
There are \(\gg L\) solutions of \eqref{eq:surface} in the box \(\max(|x|,|y|,|z|)\le L\) satisfying the prescribed congruences, the weight condition, \(z>0\), and \(\gcd(x,y)=1\).
\end{lemma}
\begin{proof}
The invariant real volume of this box on \(\mathcal X\) is asymptotic to a positive constant times \(L\). Indeed a fixed linear change in \(x,y\) puts the equation in the form \(X_1^2+X_2^2=z^2+D\). The measure in polar coordinates is a constant times \(\dd\theta\,\dd z\). At angle \(\theta\) the box conditions in the first two variables bound \(\sqrt{z^2+D}\) by \(L\) times a positive continuous function of \(\theta\). This also gives the volume asymptotic for either half of the box.

The group \(\operatorname{Spin}(q)\) is simply connected and \(\Q\)-simple, with real group isomorphic to \(\SL_2(\R)\). Its ternary representation has finite kernel and acts transitively over \(\overline{\Q}\). Lemma~\ref{lem:class} supplies an integral point. Its orthogonal complement has discriminant of square class \(6D\) in the convention \(-\det\). The stabilizer is therefore the norm-one torus of \(E\), with no nontrivial rational characters. Its Lie algebra is the fixed algebra of the rational involution induced by reflection in the point. These are the hypotheses (i)--(iv) of Browning and Gorodnik \cite{BG}. We use the weighted estimate in the first part of \cite[Cor.~2.6]{BG}. The additional semisimplicity hypothesis in the second part fails for this torus. For a class \(\xi\bmod m\) we obtain
\begin{equation}\label{eq:BG}
 \#\{\mathbf v\in\mathcal X(\Z):\norm{\mathbf v}_\infty\le L,\
 \mathbf v\equiv\xi\bmod m\}
 =\int_{\mathcal X(\R)_L\times\Omega(\xi,m)}\!\!\!\!\!\!\omega\,\dd\mu
  +O\bigl(m^7L^{1-\rho}\bigr)
\end{equation}
for some \(\rho>0\), uniformly in \(m,\xi\). Here \(\Omega(\xi,m)\) denotes the finite integral adelic points in this class and \(\mu\) is the invariant adelic measure of \cite{BG}. The dimensions of the stabilizer and group give the exponent \(1+2\cdot3=7\).

The locally constant weight \(\omega\) of Borovoi and Rudnick \cite{BR,Bor} is \(2\) on adelic orbits containing a rational point and \(0\) otherwise \cite[discussion of (1.10)]{BG}. The real hyperboloid is a single real orbit. Thus \(\omega\) is constant on the product of that orbit with some finite adelic congruence neighborhood of the corrected tuple. Lemma~\ref{lem:class} puts a diagonal integral point in this product, so the constant is \(2\). Shrink the neighborhood to impose the fixed conditions and primitivity at the bad primes, including those dividing \(6aUMeDN\). It still has positive measure.

At a remaining prime \(\ell\), the equations \(x=y=0\) leave at most two values of \(z\bmod\ell\). There are \(\ell^2+O(\ell)\) points in total, by the elementary finite-field count for a nondegenerate ternary form at a nonzero level. They are smooth and each has the same relative measure by lifting. Thus the excluded fraction is \(O(\ell^{-2})\). Enlarge the fixed set to include any small primes as needed. The allowed fractions have positive infinite product, which bounds all their finite products from below. Applying \eqref{eq:BG} to a finite union of classes for each fixed cutoff \(P_0\) gives at least \(c_0L\) points primitive through \(P_0\) for large \(L\), with \(c_0>0\) independent of \(P_0\). The lower threshold for \(L\) may depend on \(P_0\).

For each fixed \(P_0\), asymptotically half of these points have \(z>0\). Indeed the integral points form finitely many arithmetic lattice orbits \cite[proof of Cor.~2.6]{BG}, each splitting into finitely many orbits under a fixed congruence subgroup. The real group is simple modulo its finite center, so the projection condition of Eskin and McMullen is automatic. The stabilizer meets the lattice in a lattice by rational anisotropy of the torus. Apply \cite[Thm.~1.4]{EM} to each orbit in the full box and in its positive half. Both families are well rounded. A neighborhood of the identity of size \(\lambda\) moves the boundaries only within the shell of radii \((1\pm O(\lambda))L\) and a strip \(|z|\ll\lambda L\), of combined volume \(O(\lambda L)+o(L)\). The two half volumes agree. We can thus decrease \(c_0\) by a fixed factor without requiring uniformity in \(P_0\) in this step.

For \(P_0<\ell\le L^\eta\) use \eqref{eq:BG} on the full box for the at most two forbidden classes modulo \(\ell\), dropping all other restrictions. The implied constant is then independent of \(P_0\). Since \(\omega\le2\), the cost is
\[
 \ll L/P_0+L^{1-\rho+8\eta}.
\]
Fix \(0<\eta<\min(1/3,\rho/8)\) and then \(P_0\) large enough that the first term costs less than \(c_0L/2\). With this \(P_0\) fixed, let \(L\) tend to infinity.

If \(\ell>L^\eta\) divides both \(x\) and \(y\), then \(\ell^2\mid z^2+D\). For \(\ell\le L^{2/3}\), at most two roots modulo each \(\ell^2\) give \(O_D(L^{1-\eta}+L^{2/3})\) possible \(z\) altogether. For \(\ell>L^{2/3}\) write
\[
 z^2-d\ell^2=-D,\qquad 1\le d\ll_D L^{2/3}.
\]
If \(d\) is a square, factor the left side. Otherwise group the solutions by \((z,\ell)\bmod D\). For two solutions in one class the quotient
\[
 \frac{z_1+\ell_1\sqrt d}{z_2+\ell_2\sqrt d}
 =-\frac{z_1z_2-d\ell_1\ell_2+(\ell_1z_2-z_1\ell_2)\sqrt d}{D}
\]
belongs to \(\Z[\sqrt d]\) and has norm one. A positive unit of norm one greater than \(1\) has integral trace at least \(3\). Consequently the elements \(z+\ell\sqrt d\) in a class grow by at least a fixed factor in increasing order, and all lie between \(1\) and \(O_D(L)\). There are \(O_D(\log(2L))\) solutions per \(d\), uniformly in \(d\).

Finally, the injective map
\begin{equation}\label{eq:inj}
 (x,y)\longmapsto 4a(Nx+hy+U\sqrt{-6}\,y)
\end{equation}
takes the solutions for a fixed \(z\) to elements of \(\Z[\sqrt{-6}]\) of norm \(4aNe(z^2+D)\). The ring has two units. Counting ideals and using the divisor bound gives \(O_\nu(L^\nu)\) possibilities for every \(\nu>0\). Taking \(0<\nu<\eta<1/3\) makes the entire loss for \(\ell>L^\eta\) equal to \(o(L)\). This proves the lemma.
\end{proof}

\subsection{From columns to distinct bends}
Let \(R_L(z)\) count the pairs retained in Lemma~\ref{lem:primitive}. We use the distribution of the prime factors of \(z^2+D\) to determine the multiplicities that account for most of the pairs.

\begin{lemma}\label{lem:moments}
For every fixed real \(w>0\),
\begin{equation}\label{eq:moment}
 \sum_{1\le z\le L}R_L(z)^w\ll_w L(\log L)^{2^{w-1}-1}.
\end{equation}
\end{lemma}
\begin{proof}
In \eqref{eq:inj} count all integral ideals of the indicated norm. This gives \(R_L(z)\ll g(z^2+D)\) with \(g\) multiplicative. At a prime \(\ell\nmid 4aNe\), the factor \(g(\ell^j)\) is \(j+1\) for a split prime of \(\Q(\sqrt{-6})\), \(1\) for a ramified prime, and the indicator of even \(j\) for an inert prime. At the finitely many primes dividing \(4aNe\) take \(g(\ell^j)=j+1\), absorbing the fixed exponents of \(4aNe\) in the implied constant.

Put \(P_1(z)=z^2+D\) and let \(\rho_1(m)\) count its roots modulo \(m\). This polynomial is irreducible since \(D>0\), and \(P_1(0),P_1(1)\) are consecutive. Thus it has no fixed prime divisor. For \(w>0\), \(g^w\) is multiplicative on coprime products and \(g(n)^w\le\tau(n)^w\le2^{w\Omega(n)}\), with \(\tau(n)^w\ll_{w,\nu}n^\nu\) for each \(\nu>0\). These are the required growth bounds in Nair and Tenenbaum \cite[Thm.~1]{NT}, also stated in \cite[Thm.~1 of the preprint]{Hen}. In the notation of \cite{NT} take \(k=r=1\), degree two, \(x=y=T\), \(\delta=1\) and \(0<\varepsilon<1/32\). The discriminant is fixed. Dropping the coprimality restriction in \cite[(16), (18)]{NT} and extending the nonnegative sum to an Euler product gives, on \(T<z\le2T\), the upper bound
\[
 \ll_w T\prod_{\ell\le T}\left(1-\frac{\rho_1(\ell)}{\ell}\right)
 \prod_{\ell\le T}\left(1+\sum_{j\ge1}
 \frac{g(\ell^j)^w\rho_1(\ell^j)}{\ell^j}\right).
\]
At good primes \(\rho_1(\ell)=1+(\frac{-D}{\ell})\), and roots lift uniquely. For each fixed bad prime the numbers \(\rho_1(\ell^j)\) are bounded in \(j\), by removing the valuation of \(D\) and using the unit square-root bound. The terms of order at least two therefore contribute \(O_w(1)\) to the logarithm. The characters of \(-D\) and \(-6\) are nontrivial and distinct since \(6D\) is nonsquare. The first product is \(\ll1/\log T\). In the second product the first-order term at a good prime is \(2^{w+1}/\ell\) when both characters are \(+1\), and zero otherwise. The harmonic sum of this set of primes is \(\tfrac14\log\log T+O(1)\) by partial summation and the prime number theorem in fixed progressions \cite[Cor.~5.29]{IK}. This gives \eqref{eq:moment} by dyadic summation.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:quad}]
It suffices to take \(0<\epsilon<\log2\). Write \(\kappa=\log2\) and \(H_\pm=(\log L)^{\kappa\pm\epsilon/2}\). For small fixed \(h_0>0\), the mass of the pairs outside this range satisfies
\[
 \sum_{R_L(z)<H_-}R_L(z)+\sum_{R_L(z)>H_+}R_L(z)
 \le H_-^{h_0}\sum_z R_L(z)^{1-h_0}
     +H_+^{-h_0}\sum_z R_L(z)^{1+h_0}.
\]
By Lemma~\ref{lem:moments} the right side is \(o(L)\), since the derivative of \(2^{w-1}-1\) at \(1\) is \(\kappa\). More explicitly, both exponents of \(\log L\) are \(-h_0\epsilon/2+O(h_0^2)\). Lemma~\ref{lem:primitive} leaves \(\gg L/H_+\) positive \(z\) with \(R_L(z)\ge H_-\). Opposite columns correspond to the same circle and there are no further repetitions by \eqref{eq:W}. The value \(f(s)=(z^2-\Delta)/(4a)\) increases strictly for \(z>0\). Discarding boundedly many \(z\) ensures \(s,f(s)>0\). Take \(L=\lfloor\sqrt{aY}\rfloor\) and absorb fixed factors using the slack in \(\epsilon\).
\end{proof}

\section{Choosing a center for a square family}\label{sec:centers}

For \(f(n)=c_1n^2\) the difficulty in applying Proposition~\ref{prop:quad} occurs at the prime factors of \(U\). At such a prime \(\ell\ge5\), the tangent form has rank one. If the marked bend is \(R\) and \(\ell\nmid c_1R\), a solution with \(n\) a unit requires
\[
 \left(\frac{e c_1 R}{\ell}\right)=1.
\]
We construct a center \(U=p\) or \(2p\) so that there is just one such test. The next lemma supplies the choice of sign needed before selecting \(p\).

\subsection{Changes of marked edge}
For odd \(v\), write \([v]=(v-1)/2\bmod2\), and for positive odd \(v\) let \((u/v)\) denote the Jacobi symbol. We use capital letters for circles and, in arithmetic expressions, for their bends. Spatial triples denote the labels modulo \(6\), with the last coordinate suppressed. In the frame with center \((1,0,1)\) and mark \((1,1,0)\), substitution in \eqref{eq:W} gives
\begin{equation}\label{eq:weights}
\begin{array}{c|cccc}
 e&1&2&3&6\\ \hline
 \text{label}&(1,1,0)&(0,-1,1)&(1,-1,0)&(0,1,1).
\end{array}
\end{equation}
More generally, write the center label as \(i+k\) and the mark as \(i+j\), with \(i,j,k\) distinct signed coordinate vectors on different axes. In order of increasing weight the four labels are \(i+j,k-j,i-j,k+j\). This rule is independent of the chosen actual pair in the labels, since \(G\) fixes the labels and signed permutations preserve the rule. In particular switching the mark from \(i+j\) to \(k-j\) gives the old mark weight two.

Whenever finitely many local column conditions are imposed below, they are open conditions satisfied by primitive local pairs. Choose a primitive residue column by the Chinese remainder theorem and lift as in Theorem~\ref{th:local}. The form at a positive center is positive definite, so the bend can be made arbitrarily large. To make the new neighbor prime to the center away from \(6\), use a column representing a nonzero value at each prime \(\ell\ge5\) of the center, possible by the rank-one calculation in that theorem. If the old mark is already a unit there, its column suffices.

\begin{lemma}[Changing a Jacobi symbol]\label{lem:sign}
Let \(A,R\) be tangent circles of positive bends, with \((A,6R)=1\) and \(6\mid R\). For either sign there is a positive tangent pair with the same ordered labels and the same respective bends modulo \(24\), still satisfying these coprimalities, for which
\[
 \chi(A,R)=\left(\frac{R}{A}\right)
\]
has the specified sign. The new even bend can also be made coprime to any fixed positive integer prime to \(6\).
\end{lemma}

\begin{proof}
We first describe a move with \(A\) fixed. Replace \(R\) by a neighbor \(T\) of weight one with respect to \(R\). The same move will be used when \(R\equiv A\ne0\bmod3\). In either case \(N=A+R\) is a unit at \(2,3\). We have \(T\equiv R\bmod3\), and \(\chi(A,T)=\chi(A,R)\) if \((A,T)=1\), since
\begin{equation}\label{eq:complete}
 NQ_A(r,s)=(Nr+hs)^2+6A^2s^2
\end{equation}
gives \(T/R\) a nonzero square modulo every prime dividing \(A\). At \(2\), \(r\) is odd. The possibilities for \(T\bmod8\) are
\begin{equation}\label{eq:evenpair}
 R,\qquad -2A-R.
\end{equation}
Indeed \(N(A+T)\) is \(1\) or \(7\bmod8\) according as \(s\) is even or odd. Either class can be lifted with arbitrary higher binary digits. Take \(s=0\) or \(1\) locally and solve for the odd square in \eqref{eq:complete}. Denote the class divisible by \(4\) in \eqref{eq:evenpair} by \(d\in\{0,4\}\). The other class is \(-2A-d\bmod8\).

\smallskip\noindent\emph{A path of three edges.}
From \(A,T\) choose \(W\) at \(T\) of weight two relative to \(A\). At \(W\) choose \(C\) of weight two relative to \(T\). The ordered edge now used is \(C,W\). By \eqref{eq:weights} the successive labels in a suitable frame are
\[
 \underbrace{(1,1,0)}_{A},\quad
 \underbrace{(1,0,1)}_{T},\quad
 \underbrace{(0,-1,1)}_{W},\quad
 \underbrace{(-1,-1,0)}_{C}.
\]
The rule applied a second time to the new ordered edge restores the original labels. Make each adjacent pair coprime away from \(6\), as above. At \(3\), the weight-two equations give
\[
 2(T+W)\equiv A+T,\qquad 2(W+C)\equiv T+W\pmod3 .
\]
Thus if \(3\mid T\), then \(W\equiv C\equiv-A\bmod3\). If \(T\equiv A\not\equiv0\bmod3\), then \(3\mid W\) and \(C\equiv-A\bmod3\).

\smallskip\noindent\emph{Choices at \(2\).}
On the first path write \(T=2^i3^j t_1\), \(W=2^k b_1\) with \(j\ge1\) and \((t_1 b_1,6)=1\). For \(\sigma=(-1)^{(A-1)/2}\) the two available choices for each \(d\) have the following effects.
\begin{equation}\label{eq:signrows}
\begin{array}{ccllc}
 d & & T & W & \chi(A,T)\chi(C,W)\\ \hline
 0 & \mathrm{I} & i=6 & k=3,\ b_1\equiv A\bmod8 & \sigma\\
 4 & \mathrm{II} & i=2 & k=2,\ T+W\equiv16\bmod32 & -\sigma\\
 0 & \mathrm{III} & T\equiv-2A\bmod8 & W\equiv T\bmod8 & -\sigma\\
 4 & \mathrm{IV} & T\equiv2A\bmod8 & W\equiv T\bmod8 & \sigma
\end{array}
\end{equation}
The \(T\)-conditions are available by \eqref{eq:evenpair}. At \(T\) take \(r\) even, \(s\) odd and \(3\nmid r\), and write \(z=(A+T)r/2+(h/2)s\) in the marking at \(T\). Then
\[
 (A+T)(T+W)/2=z^2+6(T/2)^2s^2 .
\]
We can prescribe \(z\) at \(2\) since \(A+T\) is odd. In row I take \(z\equiv2\bmod4\). Dividing by \(4\) on the right leaves \(1\bmod8\), whence \(W/8\equiv A\bmod8\). In row II take \(4\mid z\). The right side is \(8\bmod16\). In rows III and IV take \(2\mid z\). The right side is \(2\bmod4\), so \(T+W\equiv4\bmod8\), giving the asserted \(W\).

In all rows \(4\mid T+W\) and \(T\equiv W\bmod4\). In a common frame for the edge \(T,W\), let the two forms have common coefficients \(T+W,h_1\) and last coefficients \(H_T,H_W\). The relation \((T+W)H_T-h_1^2=6T^2\) gives \(4\mid h_1\). As \(A\) has weight two at \(T\) relative to \(W\), and \(C\) has weight two at \(W\) relative to \(T\),
\[
 A+T\equiv H_T/2,\qquad C+W\equiv H_W/2\pmod8.
\]
Here the first column entry is even and the second odd, and \(H_T,H_W\) are even. Since \(H_T-H_W=6(T-W)\), it follows that \(A-C\equiv2(T-W)\equiv0\bmod8\). In particular \(C\) is odd. This calculation at \(2\) also holds on the second path, where the roles at \(3\) are reversed.

\smallskip\noindent\emph{Calculation of the multiplier.}
Applying \eqref{eq:complete} at \(T\) with mark \(A\) and at \(W\) with mark \(T\) gives
\[
 (A/t_1)=(2W/t_1),\qquad (C/b_1)=(2T/b_1).
\]
For example, at each prime of \(t_1\) the product \(A(2W)\) is a square unit. Expanding \((T/A)(W/C)\) and using reciprocity on \(t_1,b_1\) now gives
\begin{equation}\label{eq:mult}
 \begin{split}
 &(2/A)^i(3/A)^j(2/C)^k
 (2/t_1)^{k+1}(2/b_1)^{i+1}(3/b_1)^j\\
 &\hspace{32mm}{}\cdot(-1)^{[t_1]([A]+[b_1])+[b_1][C]} .
 \end{split}
\end{equation}
In row I one has \(b_1\equiv A\bmod24\). In row II,
\(b_1\equiv4-3^jt_1\bmod8\) and \(b_1\equiv-A\bmod3\). Hence
\((2/t_1)(2/b_1)=-(-1)^j\) and \([b_1]=1+j+[t_1]\bmod2\).
In rows III and IV, \(i=k=1\), \(b_1\equiv3^j t_1\bmod4\) and \(b_1\equiv A\bmod3\). In these two rows \eqref{eq:mult} reduces to \((-1)^{[b_1]}\), with \(b_1\equiv-A,A\bmod4\), respectively. These substitutions, using \((3/v)=(-1)^{[v]}(v/3)\), give the last column of \eqref{eq:signrows}.

\smallskip\noindent\emph{Returning to the given labels.}
Both branches give \(C\equiv A\bmod8\) and \(C\equiv W\equiv-A\bmod3\). Put \(l=-2A-d\bmod8\). In rows I and II, \(W\equiv d\bmod8\), and in rows III and IV, \(W\equiv l\bmod8\). Hence \eqref{eq:evenpair} at \(C\) gives the same pair \(\{d,l\}\) in either branch, with \(C+W\) a unit at 2 and 3.

Use a weight-one move at \(C\) to replace \(W\) by \(T'\equiv l\bmod8\), preserving the symbol. Follow the second path \(C,T',W',A_*\) with the valuation-one choice at 2. Then \(W'\equiv l\bmod8\) and \(A_*\equiv A\bmod8\). Since \(T'\equiv C\bmod3\), we have \(3\mid W'\) and \(A_*\equiv-C\equiv A\bmod3\). Read the path backwards. Both weight-two moves reverse to weight-two moves by \eqref{eq:weights}. Thus the reversed path is in row III if \(d=0\) and row IV if \(d=4\). Its multiplier is respectively \(-\sigma\) or \(\sigma\), independently of the first branch. Since \(A_*\equiv A\bmod8\), both paths use the same \(\sigma\). The product of the two multipliers is \(-1\) for an initial choice of row I or II and \(+1\) for row III or IV. Both ordered labels have returned and \(A_*\equiv A\bmod24\). A final weight-one move at \(A_*\) restores \(R\bmod8\) while keeping the even bend divisible by 3.

At this last step we may avoid zero for the new even bend at any prescribed primes \(\ell\ge5\). If \(\ell\) divides the odd center, use the old mark locally. Otherwise use nondegeneracy and choose a nonzero represented sum different from the center. This completes the proof.
\end{proof}

\subsection{Prime and twice-prime centers}
\begin{prop}\label{prop:prime}
Let \(c_1\) be any positive integer. Suppose \eqref{eq:compat} holds for \(f(n)=c_1 n^2\). There is a positive center and a marking for which the target label has weight \(e\) and the hypotheses of Proposition~\ref{prop:quad} hold, after possibly restricting the progression. One may take \(U=p\) for an even target and \(U=2p\) for an odd target, with \(P=p\) an arbitrarily large prime.
\end{prop}
\begin{proof}
Choose a compatible \(n_0\) in the progression, replace the progression by its subclass through \(n_0\) modulo \(\operatorname{lcm}(24,M)\), and denote the new modulus by \(M\). Put \(v=c_1n_0^2\).

By a signed change of axes in \eqref{eq:chart} we may take \(X,Y\) odd, \(Z\) even and \(X\equiv Y\equiv-Z\bmod3\). Write
\[
 \begin{aligned}
 A&=(1,1,0), & R&=(1,0,1), & S&=(0,-1,1),\\
 A'&=(1,-1,0),& A''&=(-1,-1,0),& R'&=(1,0,-1).
 \end{aligned}
\]
In bend notation \((A,6)=1,\ 6\mid R,\ R'\equiv A\bmod3\), while \(A'\equiv0\) and \(A''\equiv-A\bmod3\). These frames cover all targets. For an even label, take its odd-coefficient axis first with the sign of that vertex and choose the other two signs to satisfy the displayed condition modulo \(3\). The target is \(R\) or \(R'\). For an odd label divisible in bend by \(3\), choose the signs to make it \(A'\), and for an odd label prime to \(3\) make it \(A''\). The conditions on \(X,Y\) then hold since neither vanishes modulo \(3\). We use these labels to specify the orbits of actual circles. In each new edge frame, the coefficients are those pulled back to that frame.

We will choose \(A,R\) as in Lemma~\ref{lem:sign}. For both signs make \(R\) coprime to the product \(m\) of the distinct primes \(\ell\ge5\) dividing \(c_1 M\). Mark \(A\) at \(R\), so \(N=A+R\). We first describe the requirements at the small primes for each target and then choose the sign and prime together.

\smallskip\noindent\emph{Even target.}
With center label \(A\) and mark \(R\), take \(e=1\) for \(R\) and \(e=3\) for \(R'\). Require
\begin{equation}\label{eq:evenlift}
 R\equiv(e-1)A+e v\pmod8 .
\end{equation}
The right side depends on the odd label only modulo \(4\) and is even. Theorem~\ref{th:local} gives a positive \(R\) with this lift modulo \(8\) and \(3\mid R\). Choose a positive neighbor \(A\) of its specified label coprime to \(R\), using weight one with an initial mark of that label and the rank-one test at the prime divisors of \(R\) outside \(6\). Lemma~\ref{lem:sign} preserves \eqref{eq:evenlift}.

For any sufficiently large prime \(p=Q_R(r,s)-R\) with a primitive column, \(p+R\) is a unit at \(2,3\), so \((r,6)=1\). Hence \(U=p\) is an actual center of label \(A\). At \(2\), \(N(p+R)=(Nr+hs)^2+6R^2s^2\equiv1\bmod8\). Reduction at \(3\) gives \(p\equiv A\bmod3\). Thus \(p\equiv A\bmod24\). Modulo each odd prime dividing \(R\), the same identity gives \(p/A\) a square unit. Reciprocity, including the factor at \(2\), gives
\begin{equation}\label{eq:evenchar}
 (R/p)=(R/A).
\end{equation}
Mark \(R\) at \(p\). Equation~\eqref{eq:evenlift} makes \(e(p+v)/(p+R)\) a square unit at \(2\), so we can take \(y=0\) in \eqref{eq:target}. At \(3\) do the same when \(e=1\). For \(e=3\), put \(x=0\). The last coefficient of the new form has \(H/3\equiv2p^2/(p+R)\equiv-p\equiv p+v\bmod3\). Thus \(y\) may be chosen a unit. All these choices use \(n=n_0\) locally.

\smallskip\noindent\emph{Odd target.}
Here \(v,c_1\) are odd. The center will have label \(S\), with mark \(R\). By \eqref{eq:weights}, \(e=6\) for \(A'\) and \(e=2\) for \(A''\). Take a positive \(A\) such that
\begin{equation}\label{eq:oddlift}
 v\equiv
 \begin{cases}
 3A+4\bmod8&\text{for }A',\\
 A\bmod8&\text{for }A''.
 \end{cases}
\end{equation}
These lifts are compatible modulo \(4\), since the seed bends \(A',A''\) differ from \(A\) by \(2Y,2(X+Y)\), respectively. Apply Theorem~\ref{th:local} to \(A\). At \(A\) choose a positive neighbor \(R\) coprime to \(A\) in its specified label. Use \eqref{eq:evenpair} to arrange \(R=2u\) with \(u\) odd. Again Lemma~\ref{lem:sign} preserves the selected residues.

Use primes \(p\) represented primitively by \(F(r,s)-u\), where
\[
 F(r,s)=Q_R(2r,s)/4=Nr^2+hrs+(H/4)s^2.
\]
Here \(4\mid H\) since \(NH=h^2+6R^2\) and \(N\) is odd. As \(F=p+u\) is even, primitivity forces \(s\) odd. Since \(3\mid u\) and \(F\equiv Nr^2\bmod3\), we have \(3\nmid r\) and \(p\equiv A\bmod3\). The column \((2r,s)\) is primitive of weight two, giving the actual bend \(Q_R(2r,s)/2-R=2p\) of label \(S\). Furthermore,
\begin{equation}\label{eq:oddcomp}
 N(p+u)=(Nr+hs/2)^2+6u^2s^2 .
\end{equation}
The square on the right is even, so \(p+u\equiv2\bmod4\) and \(p\equiv u\bmod4\).

To check \eqref{eq:target} at \(2,3\), move the actual edge \(R,U\) to a seed edge and take the common neighbor in its triangular face. Its label is \(A'\), of weight three relative to \(A\) at \(R\). In general, at an even bend \(E_0\) with odd mark \(J\), an odd neighbor of weight three has bend \(3J+2E_0\bmod8\). Indeed the first column entry is odd by the parity of the represented sum, and \eqref{eq:complete} gives \(3(E_0+J)(E_0+\text{bend})\equiv1\bmod8\). Thus this \(A'\) has bend \(3A+2R\equiv3A+4\bmod8\). A neighbor of label \(A''\) has weight three relative to \(A'\) at \(U\), hence bend \(3(3A+4)+2U\equiv A\bmod8\). Their bends modulo \(3\) are \(0,-A\), respectively, and \(U\equiv-A\bmod3\). The sum of either bend with \(U\) is therefore a unit at \(2,3\). For the selected neighbor of bend \(J_0\), the ratio \((U+v)/(U+J_0)\) is a square unit at both primes. In the marking at \(U\) with mark \(R\), multiply the actual column by the corresponding local square root. This preserves weight and primitivity and solves the equation at \(n=n_0\).

\smallskip\noindent\emph{The choice of prime.}
We use \cite[Thm.~1.1(2)]{FHRSS} with shift \(-\lambda\) and multiplier one. In the case needed here, a positive definite primitive integral binary form \(F_0\) of discriminant \(D_0\not\equiv5\bmod8\), with first coefficient prime to \(2D_0\), primitively represents \(p+\lambda\) for arbitrarily large primes \(p\equiv l\bmod m\) provided
\[
 \lambda\ne0,\qquad (m,2D_0)=1,\qquad (l(l+\lambda),m)=1.
\]
Take \((F_0,\lambda)=(Q_R,R)\) or \((F,u)\), respectively. The discriminants are \(-24R^2,-24u^2\). The leading coefficient \(N=A+R\) is prime to twice the respective discriminant. This implies primitivity, since any common prime of the coefficients divides the discriminant. Positive definiteness follows from \eqref{eq:form}, and \((m,2D_0)=1\) by construction.

For each sign branch prescribe \(p\bmod m\) by the Chinese remainder theorem. At every \(\ell\mid m\) exclude \(0,-\lambda\) and the class giving \(U+v=0\bmod\ell\). At primes \(\ell\mid m\) dividing \(c_1\), require in addition that \(p\) be a nonzero square modulo \(\ell\). There \(v\equiv0\bmod\ell\), so the last excluded class is zero. Of the \((\ell-1)/2\ge2\) nonzero squares at most one is excluded, even for \(\ell=5\). For \(\ell\nmid c_1\) there is no square condition and at most two of the \(\ell-1\) nonzero classes are excluded.

We require
\begin{equation}\label{eq:char}
 \left(\frac{e c_1 R}{p}\right)=1.
\end{equation}
For even targets the factor \((e c_1/p)\) is independent of the branch, by reciprocity, the square prescriptions and \(p\equiv A\bmod24\). Equation~\eqref{eq:evenchar} supplies either sign for the remaining factor. For odd targets write \(eR=2e u\). The symbol \((2e c_1/p)\) is independent of the branch since \(2e=4\) or \(12\), \(c_1\) is odd and \(p\bmod12\) is fixed by \(u\bmod4,A\bmod3\). By \eqref{eq:oddcomp}, \((p/u)=(A/u)\) for \(p\) sufficiently large. Consequently
\[
 (u/p)=(-1)^{[u][p]}(A/u)
       =(-1)^{[u]([p]+[A])}(2/A)\chi(A,R).
\]
The factor multiplying \(\chi(A,R)\) is fixed by the residues retained in Lemma~\ref{lem:sign}. Choose the branch giving \eqref{eq:char}, then apply the shifted-prime theorem in the chosen progression. Only a fixed form and a fixed progression are needed for this application.

\smallskip\noindent\emph{The remaining local conditions.}
Take \(p\) larger than all the fixed parameters. At \(p\) use \(n=1\) locally. The leading coefficient of \(Q_U\) is \(U+R\equiv R\not\equiv0\bmod p\). By \eqref{eq:char} there is a solution with \(y=0\) and \(x\) a unit, which lifts smoothly. The completed variable is \(2c_1n\), a unit at \(p\). At each \(\ell\mid m\) take \(n=n_0\). At any other \(\ell\ge5\), \(\ell\ne p\), choose \(n\) so that \(U+c_1n^2\) is a unit. In both cases the form is nondegenerate and the target is a unit, giving a primitive solution by lifting. Finally \(D=4c_1 U\) has \(v_p(D)=1\). This verifies Proposition~\ref{prop:quad} with \(P=p\).
\end{proof}

\section{The quadratic criterion and its consequences}\label{sec:completion}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Necessity follows from \eqref{eq:introlocal}. Suppose \eqref{eq:compat} holds. If \(\Delta=b^2-4ac=0\), Gauss's lemma gives \(f(s)=c_1(us+v_0)^2\) with \(c_1,u\) positive integers and \(v_0\in\Z\). Apply Propositions~\ref{prop:prime} and~\ref{prop:quad} to \(c_1 n^2\) with \(n\equiv us_0+v_0\bmod uM\). Every sufficiently large positive \(n\) in this class gives a positive \(s\), so the result follows.

Assume \(\Delta\ne0\). Choose a compatible \(s_0\) in the progression and refine the modulus to \(\operatorname{lcm}(24,M)\), again called \(M\). Put \(v=f(s_0)\). Choose a positive circle of bend \(T\equiv v\bmod24\) in the target orbit with \(4aT+\Delta\ne0\), possible by Theorem~\ref{th:local}. At \(T\) mark a neighbor with bend sum prime to \(6\), as in that proof. For a fixed prime \(P\nmid 6a\Delta MT(4aT+\Delta)\), choose a large positive neighbor \(U\) of weight one at \(T\) satisfying
\begin{align}
 U(U+v)&\not\equiv0\pmod\ell &&(\ell\ge5,\ \ell\mid a\Delta MT),\label{eq:avoid}\\
 v_P(4aU-\Delta)&=1.\label{eq:auxP}
\end{align}

If \(\ell\nmid T\), at least four nonzero values of \(T+U\) are available modulo \(\ell\), at most two of them excluded by \eqref{eq:avoid}. If \(\ell\mid T\), the rank-one form gives at least two nonzero values, with at most one further exclusion. At \(P\) the form represents the nonzero residue \(T+\Delta/(4a)\) smoothly. We may choose the next digit to avoid divisibility of \(4aU-\Delta\) by \(P^2\). Use the weight-one column \((1,0)\) locally at \(2,3\) and combine the conditions by the primitive lift of Section~\ref{sec:local}. Take \(U\) large enough that \(D=4aU-\Delta>0\). Notice \(P\nmid U\).

Mark \(T\) at \(U\), so the target has weight one. At \(2,3\), the ratio \((U+v)/(U+T)\) is a square unit. At the primes in \eqref{eq:avoid} use \(s=s_0\), since both the determinant and the required value are units. If \(\ell\ge5\) divides \(U\), then \(a,\Delta,M,T\) are units there by \eqref{eq:avoid}. Choose \(s\bmod\ell\) so that \(f(s)/(U+T)\) is a nonzero square. There are at least \((\ell-3)/2\) choices. Indeed the quadratic character sum has absolute value one, by completing the square and counting solutions of a difference of squares equal to a nonzero constant, and at most two arguments give zero. Lift \(x\) with \(y=0\). At any remaining prime \(\ell\ge5\) choose \(s\) so that \(U+f(s)\) is a unit and use nondegeneracy. Proposition~\ref{prop:quad} now proves the theorem.
\end{proof}

\subsection{Integral content and specified coordinates}\label{sec:poly}
For \(B=gB_0\) with \(B_0\) primitive and \(g\ge1\) integral, replace the congruence in \eqref{eq:compat} by \(f(s)\equiv gt\bmod gd_t\), where \(t=B_0(V)\). The same conclusion holds even for a quadratic polynomial integer-valued on \(\Z\). Indeed, through a compatible parameter \(s_*\) use the progression \(s=s_*+2gMj\). The polynomial \(f(s_*+2gMj)/g\) has integral coefficients by the binomial basis for integer-valued quadratics. Apply Theorem~\ref{th:main} in primitive scale at height \(Y/g\), using a smaller \(\epsilon\) to absorb fixed factors.

\begin{cor}[Prescribing a circle modulo an integer]\label{th:poly}
Suppose \(f(s_*)>0\) is the bend of a specified circle \(V_*\) in an integral cuboctahedral packing. For every \(M\ge1\), the bounds of Theorem~\ref{th:main} hold with \(s\equiv s_*\bmod M\), all the representing circles in \(GV_*\), and each congruent to \(V_*\) in all four coordinates modulo \(M\).
\end{cor}
\begin{proof}
By the preceding substitution take primitive scale and integral coefficients. Put \(T=f(s_*)\) for the bend in this normalization (using the transformed parameter if necessary). Mark any neighbor at \(T\) and fix a prime \(P\equiv1\bmod24\) outside the divisors of \(6aMT\). The tangent form at \(T\) splits modulo \(P\) since \(-6\) is a square there. Thus \(T+\Delta/(4a)\), even if zero, has a nonzero smooth representing column modulo \(P\). Lift this column as in \eqref{eq:auxP}, using \((1,0)\) locally at 2 and 3. The primitive lift gives a large positive neighbor \(U\) with \(v_P(D)=1\) and \(D>0\).

Mark \(V_*\) at \(U\), with weight one. The point \((1,0,2as_*+b)\) lies on \eqref{eq:surface}. It supplies the entire local tuple, already approximable, so we can use Lemmas~\ref{lem:primitive} and~\ref{lem:moments} without changing any local point. This also covers \(P\mid U\). Impose \((x,y)\equiv(1,0)\bmod 6M\) in addition to the progression condition on \(z\). Formula~\eqref{eq:W} gives the required four coordinates, since the marking uses an integral change of frame.
\end{proof}

For an affine polynomial of positive integral slope \(a\) and a represented value \(f(s_*)>0\), mark that circle at a positive neighbor and take columns \((1,6aM j)\). The resulting bends are congruent to \(f(s_*)\) modulo \(aM\), giving \(\gg\sqrt Y\) distinct values in the prescribed parameter class and preserving the four coordinates modulo \(M\).

\subsection{Common curvatures}
\begin{cor}\label{cor:common}
Let two integral packings have contents \(g_i\) and specified orbits \(G V_i\) with initial bends \(g_i t_i\) for \(i=1,2\). A prescribed class \(b_0\bmod m\) contains infinitely many common positive bends in these orbits if and only if the three congruences
\[
 b\equiv b_0\bmod m,\qquad b\equiv g_i t_i\bmod g_i d_{t_i}\quad(i=1,2)
\]
have a simultaneous solution. In this case the number of distinct common bends up to \(Y\) satisfies \eqref{eq:many}. One can take the representing circles tangent to one fixed circle in each packing and obtain the multiplicity bound of Theorem~\ref{th:main} in the first packing.
\end{cor}
\begin{proof}
Necessity follows from Corollary~\ref{cor:classes}. Let \(L_0\) be the least common multiple of the three moduli. In the second packing choose a positive representative of the joint class modulo \(L_0\) by Theorem~\ref{th:local} and scaling. Mark it at a positive neighbor. The columns \((1,6L_0 j)\) give a quadratic polynomial with positive leading coefficient entirely in the joint class and orbit. Apply the criterion in the first packing. If two initial circles of the same positive bend in the class are specified, start with the second one, multiply the step \(6L_0\) by any desired coordinate modulus and use Corollary~\ref{th:poly} at the first circle. This retains the prescribed coordinate residues in both packings.
\end{proof}

When both orbits satisfy the density theorem of \cite[Thm.~1.6]{FSZ}, a union bound already gives density one in the joint class for common bends without tangency conditions. The point here is that one circle in each packing can be fixed in advance of the count.

\subsection{An elementary return argument}
There is also a direct proof of infinitude from a given positive bend \(f(s_0)\) on a circle \(V\). For \(f\in\Z[s]\) quadratic with \(a>0\), it retains the conditions of Corollary~\ref{th:poly} and gives \(\gg\log Y\) distinct values, without the counting results of Section~\ref{sec:quad}.
A positive circle has tangent circles of arbitrarily large bend by \eqref{eq:form}, using primitive columns \((1+6j,1)\). Choose one with bend \(c_0>\max(0,b^2/(4a)-c)\). In its cusp coordinates let the original circle correspond to a primitive column \(u\) of weight \(e\). Write \(Q\) for its positive definite form and \(Q(\cdot,\cdot)\) for its associated bilinear form. Choose \(v\) with \(\det(u,v)=1\) and take \(w_j=ju+v\). The integral transvection
\[
 u(z)=u+6z\det(w_j,u)w_j
\]
comes from \(\Gamma(6)\), so it gives actual circles of the original orbit and weight. Their bend is \(P(z)=\alpha z^2+\beta z+f(s_0)\), where
\[
 \alpha=36\det(w_j,u)^2 Q(w_j)/e,\qquad \beta=12\det(w_j,u)Q(u,w_j)/e .
\]
Both coefficients are integral. We can choose \(j\) arbitrarily large with \(a\alpha{}\) nonsquare. Indeed \(aeQ(ju+v)\) is an integral quadratic with negative discriminant. If all its large values were squares, the differences of their positive square roots would be integers converging to its positive limiting slope. They would eventually be constant, forcing the polynomial itself to be a square. The factors multiplying \(aeQ(w_j)\) in \(a\alpha{}\) form a nonzero rational square.

As \(j\to\infty\), \(\beta^2/(4\alpha)=Q(u,w_j)^2/(eQ(w_j))\to Q(u)/e=c_0+f(s_0)>(2as_0+b)^2/(4a)\). Take such a \(j\) and reverse \(z\) if necessary to have \(\beta>0\). Put \(D=a\alpha{}\), \(x_0=a\beta\), \(y_0=2as_0+b\). Then \(x_0>|y_0|\sqrt D\). The equation \(P(z)=f(s)\) is
\[
 x^2-Dy^2=x_0^2-Dy_0^2,\qquad x=a(2\alpha z+\beta),\quad y=2as+b.
\]
By the classical Pell theorem there is a positive norm-one unit \(\varepsilon>1\) in \(\Z[\sqrt D]\). A positive power is \(1\) modulo \(2a\alpha{}eM\) in this order. Multiplying \(x_0+y_0\sqrt D\) by its successive powers gives \(x,y\) in the original residue classes, \(s\equiv s_0\bmod M\) and \(z\equiv0\bmod eM\). Since \(x_0+y_0\sqrt D>0\), \(s\) increases to \(+\infty\) eventually. Let \(V_s\) denote the resulting circle. Its cusp column changes by a multiple of \(eM\), so \eqref{eq:W} gives \(V_s\equiv V\bmod M\), including after the integral change of frame. The successive values grow at most geometrically. This gives the logarithmic lower bound.

\section{Square curvatures with growing multiplicity}\label{sec:squares}
Theorem~\ref{th:main} requires no initial pair of circles. With a suitable pair, we can count almost all roots in a coprimality class. The centers in this section have bend \(6t^2\). For \(f(n)=n^2\) these would give \(6D=(12t)^2\) in Section~\ref{sec:quad}, so a different argument is needed. Write \(r_{B,C}(b)\) for the number of circles of bend \(b\) tangent to \(C\).
\begin{theorem}\label{th:square}
Suppose a primitive packing has a pair of tangent circles with positive bends \(m^2\) and \(6t_0^2\), where \(m,t_0>0\) and \(\gcd(m,6t_0)=1\). For every \(A>0\) and \(0<\theta<\log 2\),
\begin{equation}\label{eq:square}
 \#\{X<n\le2X:\gcd(n,6t_0)=1,\ r_B(n^2)<(\log X)^\theta\}
 \ll_{B,m,t_0,A,\theta} X(\log X)^{-A}.
\end{equation}
For \(B_*\) one may take \(t_0=3456\), so only \(\gcd(n,6)=1\) is required. Given the initial pair and the parameters \(A,\theta\), there is a finite list \(C_1,\ldots,C_J\), independent of \(X\), for which \eqref{eq:square} holds with \(r_B(n^2)\) replaced by \(\max_{i\le J}r_{B,C_i}(n^2)\). Thus one center suffices for each nonexceptional \(n\), but its index may depend on \(n\).
\end{theorem}

In \(\Pa_*\) the estimate applies to roots coprime to 6. The proof gives no numerical threshold for this asymptotic estimate. At the initial center \(a=6\cdot3456^2\), for example, the ring class group used below has order \(2a=143\,327\,232\). Indeed \(\Cl(F)\) has order two, the units are \(\{\pm1\}\), and \(|U_a|=a\) since the only primes in the conductor are the ramified primes 2 and 3. The proof uses the square subgroup and fixes the centers before taking \(X\) to infinity.

\subsection{A supply of centers from one ordered edge}
Let \(D_0\) denote the circle of bend \(b=m^2\). Write \(N=b+6t_0^2\) and use the other circle as marked neighbor in \eqref{eq:form} at \(D_0\). For \(v\in\Z\) put
\begin{equation}\label{eq:centers}
 t=t_0+mN^2v,\qquad R=1+(6t_0m-h)Nv,\qquad S=N^2v .
\end{equation}
Then \(NR+hS=m^2+6t_0t\) and \(bS=m(t-t_0)\). Taking norms of \((m-t_0\sqr)(m+t\sqr)\) gives \(Q_b(R,S)=b+6t^2\). Every prime dividing \(S\) divides \(N\) or \(v\) and hence does not divide \(R\). Also \(R\equiv1\bmod6\). The case \(v=0\) gives the marked neighbor. Thus every such \(t>0\) gives an actual tangent circle of bend \(6t^2\). In particular we can choose arbitrarily many distinct \(t_i=t_0\,2^{i\varphi(mN^2)}\), since \(mN^2\) is coprime to 6. All their prime divisors divide \(2t_0\).

Here is a certificate for the hypothesis at \(B_*\). In chronological order let \(g\) apply the spatial change \((x,y,z)\mapsto(-x,-z,y)\), then
\[
 (T_{-++},S_x^-)^2,\quad(S_y^+,T_{+++})^4,\quad S_y^+ .
\]
Although the signed permutation relabels the initial configuration, its image is the same seed set. We get \(gA_0=(31\,991,72\,299,32\,160,69\,689)\) of bend \(6\cdot3456^2\). The coefficients \((N,h,H)\) of \(B_*(gW)\) are
\[
 (72\,360\,385,-201\,541\,812,987\,185\,808).
\]
At the primitive column \((17\,941,13\,654)\), the weight is one and \(Q(17\,941,13\,654)-6\cdot3456^2=329\,533\,181^2\). Both circles reduce to their respective seeds by the descent in Theorem~\ref{th:owner}.

\subsection{The lattice attached to a center}
Fix one of these centers \(C\) of bend \(a=6t^2\) and mark \(D_0\) at infinity. Put \(N_a=m^2+a\), \(F=\Q(\tau)\), \(\tau=\sqr\), and \(\OO=\Z[\tau]\). We have \(\gcd(N_a,6a)=1\). In the coordinates \eqref{eq:form}, \(I=(N_a,h+a\tau)\) is an integral ideal of norm \(N_a\). Indeed reduction by \(\tau\mapsto-h/a\bmod N_a\) is a surjection with this kernel. Here \(a\) is invertible modulo \(N_a\) and \(N_aH=h^2+6a^2\). To see the equality with the displayed ideal, reduce in the quotient by \(N_a\) and use the invertibility of \(a\). The two reduced primitive classes of discriminant \(-24\) have forms \([1,0,6]\) and \([2,0,3]\), by the reduction inequalities. The nonprincipal ideal \((2,\tau)\) has norm two. If \(I\) were nonprincipal, their product would have a generator of norm \(2N_a\equiv2\bmod3\), which \(x^2+6y^2\) cannot attain. Thus \(I=(\beta)\) is principal.

Dividing the lattice with basis \(N_a,h+a\tau\) by \(\beta\) gives
\begin{equation}\label{eq:lattice}
 L=\Z g+\Z (h+a\tau)/\beta=\Z g+a\OO,\qquad
 g=N_a/\beta,\quad \N(g)=N_a .
\end{equation}
The first lattice has index \(a\) in \(\OO\), from the two determinants before and after division. It contains \(a\OO\) and \(g\bmod a\) is a unit of additive order \(a\), giving the last equality. The norm on its displayed basis equals \(Q_a\).
For \(\gcd(n,6t_0)=1\), \(z=n+t\tau\) is primitive in \(\OO\) and a unit mod \(a\). Set
\(U_a=(\OO/a\OO)^\times/(\Z/a\Z)^\times\).
We claim
\begin{equation}\label{eq:sqtarget}
 [g/z]\in U_a^2 .
\end{equation}
At \(2^j\parallel a\), each class has a unique representative \(1+s\tau\). Squaring gives slope \(2s/(1-6s^2)\). The map \(s\mapsto s/(1-6s^2)\) is a permutation since the difference at \(s,s'\) is \(s-s'\) times an odd unit. The squares have exactly the even slopes. Writing \(g=x+y\tau\) gives odd \(x\) and \(x^2+6y^2=m^2+6t^2\), hence \(y\equiv t\bmod2\). The two slopes of \(g,z\) have the same parity. At \(3^j\parallel a\) the projective group has odd order \(3^j\), by the same parametrization \(1+s\tau\). At a prime \(p\ge5\) dividing \(t\), the norm of \(g/z\) is a nonzero square modulo \(p\). For a split prime the projective class is the ratio of the two components and its square character is the square character of their product. For an inert prime a generator of \(\F_{p^2}^\times\) has norm generating \(\F_p^\times\), and the projective quotient is cyclic of order \(p+1\). In either case the kernel of reduction from the prime power modulo \(p\) has odd order. These local tests prove \eqref{eq:sqtarget}.

\subsection{Changing prime ideals without changing the norm}
Define \(\Cgrp_a\) to be the group of fractional \(\OO\)-ideals coprime to \(a\), modulo principal ideals generated by an element congruent locally modulo \(a\OO\) to an invertible rational integer. This is the ring class group of conductor \(a\), a finite quotient of the ray class group. The map \(U_a\to\Cgrp_a\) sending a residue to the class of a coprime principal ideal is well-defined and injective, since the only global units are \(\pm1\). Write \(G_a=\Cgrp_a^2\). For a split prime \(\ell\nmid6a\) with \(\ell\parallel n^2+a\), exactly one prime ideal \(\mathfrak l\) over it divides \((z)\). Switching it means replacing \((z)\) by \((z)\overline{\mathfrak l}/\mathfrak l\). The class of the multiplier is \([\mathfrak l]^{-2}\in G_a\), since \((\ell)\) is a scalar ideal. We can switch any subset of these primes simultaneously. For example, the split prime 5 is nonprincipal in the sense that no element has norm 5. Yet multiplying \(7+\tau\) by \((1+2\tau)/5\) gives \(-1+3\tau\). Both elements have norm \(55\), and their ideals differ only in the choice of prime over 5.

If its subset product is \([(g)/(z)]\), the resulting ideal is principal with a generator \(w\) congruent to a scalar unit times \(g\bmod a\). Its norm is \(n^2+a\), and \(w\in L\). It is primitive in \(\OO\) because away from the switched primes its ideal factors agree with those of \(z\), and at each switched prime the norm valuation is one. Therefore its two coordinates in the basis of \(L\) are primitive as well. The first coordinate \(r\) is coprime to 6, since \(Q_a(r,s)\equiv N_a r^2\equiv n^2+a\bmod6\) and both ends are units. Equation~\eqref{eq:form} produces a circle tangent to \(C\) with bend \(n^2\). Distinct subsets give distinct ideals, hence distinct cusp columns up to sign and distinct circles.

We record the elementary multiplicity argument. For a list of \(v\) elements of a finite abelian group \(G\), build its subset-product set one factor at a time. If the final set is proper, its translation stabilizer lies in a maximal proper subgroup \(\mathcal H\). All intermediate stabilizers lie in the final stabilizer. Every factor outside \(\mathcal H\) increases the size by at least one, so at most \(|G|-2\) factors lie outside \(\mathcal H\). If the final set is \(G\), the factors that increased its size, at most \(|G|-1\), already cover \(G\) by subset products. Each subset of the remaining factors can therefore be extended to achieve any given target. Each target occurs at least \(2^{v-|G|+1}\) times. This also covers the trivial group, using the second alternative. In our application the target belongs to \(G_a\) by \eqref{eq:sqtarget}.

\subsection{Counting short lists of switches}\label{sec:sieve}
The following uniform form includes \eqref{eq:square}. The indices in an interval of length \(L\) below mean \(L\) consecutive integers. All implied constants may depend on the seed edge.
\begin{theorem}\label{th:progressions}
Under the hypotheses of Theorem~\ref{th:square}, put \(n=u+Ms>0\), \(M\ge1\). In any interval of \(L\) indices \(s\), the number with
\(\gcd(n,6t_0)=1\) and \(r_B(n^2)<(\log(2L))^\theta\) is
\(O_{A,\theta}(L/(\log(2L))^A)\), uniformly in \(u\), the starting point, and \(M\), if every split prime divisor of \(M\) belongs to a fixed finite set. Alternatively the bound is uniform for \(\log(2M)\le(\log(2L))^D\) for any fixed \(D>1\). The constants may also depend on the fixed set or on \(D\). In both ranges the estimate also holds with \(\max_{i\le J}r_{B,C_i}(n^2)\) in place of \(r_B(n^2)\), with the same list for all \(M,u,L\) and intervals.
\end{theorem}
\begin{proof}
Take \(J\) centers \(C_i\) of distinct bends \(a_i=6t_i^2\) from \eqref{eq:centers}. We take \(t_i=t_0\,2^{i\varphi(mN^2)}\), so that \(\gcd(n,6t_0)=1\) implies \(\gcd(n,6a_i)=1\) for all \(i\). We choose \(J\) below in terms of \(A,\theta\). We bound the larger exceptional set defined by
\[
 \gcd(n,6t_0)=1,\qquad \max_{i\le J}r_{B,C_i}(n^2)<(\log(2L))^\theta.
\]
Indeed each local count is at most \(r_B(n^2)\). Omit the finite set of primes dividing \(6\prod_i a_i\prod_{i<j}(a_i-a_j)\). At a split prime the two roots of \(n^2+a_i\bmod\ell\) are distinct. Different \(i\) give disjoint roots. For each center and each allowed \(\ell\) use one of the two rules below.
\begin{itemize}
\item All split primes qualify. Write \(\rho_i=1\).
\item Fix a maximal proper \(\mathcal H_i<G_{a_i}\). A split prime qualifies if \([\mathfrak l]^{-2}\notin \mathcal H_i\). Write \(\rho_i=1-[G_{a_i}:\mathcal H_i]^{-1}\ge1/2\).
\end{itemize}
The orientation of \(\mathfrak l\) does not affect qualification. If \(\nu_i(\ell)=2\) for a qualifying prime and zero otherwise, the prime ideal theorem in fixed ray classes \cite[Thm.~2.1]{PT} gives
\begin{equation}\label{eq:mertens}
 \sum_{\ell\le y}\frac{\nu_i(\ell)}{\ell}=\rho_i\log\log y+O_i(1).
\end{equation}
Indeed degree-1 prime ideals supply two ideals per split prime. The inverse norms of degree-2 primes sum to a bounded quantity. The ray class group modulo \(a_i\OO\) maps onto \(\Cgrp_{a_i}\), and inverse squaring maps the latter onto \(G_{a_i}\). Both maps have equal fibers. These moduli are independent of \(M\). This use of nonprincipal prime ideals is why the coefficient for the first choice is one.

Put \(\Lambda_L=\log\log L\), \(j_0=2\lceil C \Lambda_L/2\rceil\), \(z=L^{1/(8C \Lambda_L)}\), initially for large \(L\). Retain only primes \(\ell\le z\) coprime to \(M\). In the alternative size range for \(M\), also omit \(\ell\le(\log L)^{D+2}\). The loss in \eqref{eq:mertens} from these small primes is \(O_i(\log\log\log L+1)\). The reciprocal sum for larger divisors of \(M\) is \(O(\log(2M)/(\log L)^{D+2})\). Thus the retained sum equals \((\rho_i+o(1))\Lambda_L\) uniformly. In the first range only a fixed set of split primes was lost.

Fix \(n\) in the larger exceptional set. At \(C_i\) take all \(v_i\) retained split primes with \(\ell\parallel n^2+a_i\). If the subset products form a proper subset of \(G_{a_i}\), the subgroup rule for some \(\mathcal H_i\) counts at most \(|G_{a_i}|\) switches. Otherwise, since the target belongs to \(G_{a_i}\), at least \(2^{v_i-|G_{a_i}|+1}\) distinct circles of bend \(n^2\) are tangent to \(C_i\) itself. Hence the all-split rule counts at most \(|G_{a_i}|+\theta\log\log(2L)/\log 2\) switches. Fix one combination of rules, with \(j\) centers using all split primes. Let \(W\) count all qualifying switches. Each prime counts at most once by disjointness of the roots. For the indices in question
\[
 W\le B_0+\frac{j\theta}{\log2}\log\log(2L),\qquad
 B_0=\sum_i |G_{a_i}|.
\]

For fixed \(\lambda>0\) put \(\gamma=1-\exp(-\lambda)\).
The event at \(\ell\) occupies \((\ell-1)\nu(\ell)\) residue classes modulo \(\ell^2\), with \(\nu=\sum_i\nu_i\), since over each root exactly one lift has valuation at least two. The substitution \(u+Ms\) permutes the classes. Thus its density is \(d_\ell=(1-1/\ell)\nu(\ell)/\ell\). For a squarefree product of such \(\ell\)'s the count of indices is \(L\prod d_\ell+O(\prod 2J\ell)\) by the Chinese remainder theorem. Upper Bonferroni truncation of \(\exp(-\lambda W)=\prod(1-\gamma\,1_\ell)\) at the even order \(j_0\) follows, for example, by independently selecting each event with probability \(\gamma\). Summing the rounding errors up to this order costs \(O((j_0+1)(2Jz^2)^{j_0})=O(L^{1/3})\), since the expression inside the first \(O\)-term is \(L^{1/4+o(1)}\). For \(\mu=\gamma\sum d_\ell\) the difference of the truncated main term and the complete product times \(L\) is at most \(L\mu^{j_0+1}/(j_0+1)!\), by the two consecutive Bonferroni bounds. Since \(\mu\ll J\Lambda_L\), \(C\) can make this \(O(L(\log L)^{-E})\) for any prescribed fixed \(E\). The product is at most
\[
 \exp(-\mu)\le(\log L)^{-\gamma(j+(J-j)/2)+o(1)}.
\]
Multiplication by \(\exp(\lambda B_0)(\log(2L))^{\lambda j\theta/\log 2}\) bounds the desired number of indices. Choose \(\lambda\) small enough that \(\gamma>\lambda\theta/\log2\). The saving per center is at least \(\min(\gamma/2,\gamma-\lambda\theta/\log2)>0\). Choose \(J\) to make the total saving greater than \(A+1\), then \(C\) to absorb the truncation loss even after the multiplication. Summing over the finitely many combinations of rules proves both bounds for the chosen list. For \(M=1\) take \(L=\lfloor2X\rfloor-\lfloor X\rfloor\). Since \(2L\ge X\) for large \(X\), this also proves Theorem~\ref{th:square}.
\end{proof}

Several consequences retain the exceptional-set estimate. One may impose a fixed arithmetic progression on the roots or restrict to prime roots, with relative density one in any fixed reduced progression compatible with the coprimality condition, by the prime number theorem for progressions. For finitely many fixed nonconstant affine forms in one variable the square multiplicity bound holds for all of them simultaneously outside \(O_A(X/(\log X)^A)\) inputs in \((X,2X]\) on which their absolute values are coprime to \(6t_0\). Apply Theorem~\ref{th:progressions} to each form and take a union bound. The exceptional roots for a fixed threshold of the indicated logarithmic size satisfy \(\sum_{n\ {\rm exceptional}}(\log(2n))^D/n<\infty\) for each fixed \(D\ge0\), by dyadic summation (increase \(\theta\) slightly to replace \(\log X\) by \(\log n\)).
Finally, for a general seed edge as in Theorem~\ref{th:square}, the multiplicity conclusion holds in relative density one among \emph{all} roots coprime to 6. Indeed \(\gcd(t_0,mN^2)=1\), so Dirichlet's theorem provides arbitrarily large primes \(p\equiv t_0\bmod mN^2\). Use \eqref{eq:centers} to restart with \(t_0=p\). For each fixed \(p\) only its multiples are lost, of upper absolute density at most \(1/p\). This last passage supplies a density limit without a uniform error term in \(p\).

\subsection{Entire progressions of repeated square values}
There is an exact complement to the density statement. Fix a circle of bend \(a=6t^2>0\), \(t\) an integer. If one of its neighbors has bend \(n_0^2>0\), then every positive root in an arithmetic progression through \(n_0\) gives another square bend at that same center, with any prescribed congruence on the four coordinates. 
\begin{prop}\label{prop:return}
Let \(r\ge1\) and \(n_0\ge1\) be integers, and let \(V_1,\ldots,V_r\) be distinct circles of bend \(n_0^2\). For each \(i\), suppose that \(V_i\) is tangent to a specified circle \(C_i\) of bend \(6t_i^2\) for some positive integer \(t_i\). The centers \(C_i\) may coincide. For any prescribed integer \(M\ge1\), there is a positive period \(P\) such that for every positive \(n\equiv n_0\bmod P\) each of these circles has a corresponding circle of bend \(n^2\) tangent to its original center and congruent to the original circle modulo \(M\). The corresponding circles can be taken pairwise distinct.
\end{prop}
\begin{proof}
Fix one of the circles. Write \(a=6t^2\) for the bend of its center and \(v=(u_1,u_2)^{\mathsf T}\) for its primitive cusp column of weight \(e\). Then \(Q(v)=e(n_0^2+a)\). For the coefficients in \eqref{eq:form} put
\[
 J=\begin{pmatrix}-h&-H\\N&h\end{pmatrix},\qquad
 w=(a n_0 I-tJ)v,\qquad \Delta=a(n_0^2+a).
\]
The endomorphism \(J\) is skew for \(Q\), \(J^2=-6a^2 I\), and \(\det(v,Jv)=Q(v)\). For \(j\in\Z\), direct expansion gives
\[
 Q(v+jw)=e\bigl((n_0+j\Delta)^2+a\bigr),\qquad
 \det(v,w)=-te(n_0^2+a).
\]
A common prime divisor of the two entries of \(v+jw\) would divide the determinant. Taking \(j\) divisible by \(6eMt(n_0^2+a)\) therefore ensures primitivity, preserves \(e\), and gives the original four coordinates modulo \(M\) by \eqref{eq:W}. For the finite family \(V_1,\ldots,V_r\), enlarge \(M\) to a multiple that distinguishes their finitely many four-vectors and take the least common multiple of their root periods. This proves the assertion for every root in the progression.
\end{proof}

For example, given \(r,L_0\ge1\), in \(B_*\) there is an arithmetic progression of starting roots \(s\equiv1\bmod6\) such that all \(L_0\) curvatures
\[
 (s+6j)^2,\qquad 0\le j<L_0,
\]
have at least \(r\) distinct circles for every positive \(s\) in the progression. First use Theorem~\ref{th:progressions} and a finite union bound to obtain one starting root with \(r\) witnesses at the special centers for each \(j\). Then apply Proposition~\ref{prop:return} and intersect the resulting parameter classes through this root. The same argument holds for any fixed finite family of nonconstant integral affine forms that take simultaneously positive values on a half-line and have simultaneously unit values modulo \(6t_0\) in some parameter class. The period is allowed to depend on the forms and the requested multiplicity.

\section{Varying the normalization in a prescribed congruence class}\label{sec:gaps}
The two variables in a finite gap construction are the size of the interval and the choice of packing. Both can be controlled even when the coefficients of the chart have already been fixed modulo an arbitrary integer.

\begin{theorem}\label{th:gaps}
Let \(B_0\) be any primitive integral normalization and \(M\ge1\). There is an explicit sequence of bounded primitive normalizations \(B_j\) coefficientwise congruent to \(B_0\bmod M\) and modulo 12. Write \(k_j\) for their time coefficient divided by 3 and \(m_j\) for their least positive bend. Then \(k_j\to\infty\) and \(m_j/k_j\to3-\sqrt3\). In particular, any prescribed finite interval of positive integers can be placed below the first positive bend while retaining the entire local residue spectrum of \(B_0\).

Let \(\delta\) be the critical exponent of the cuboctahedral reflection group. For each \(0<\alpha<1/(\delta-1)\), put \(R_j=k_j^{1+\alpha}\). In \([R_j,2R_j]\) the number of admissible integers missing from \(B_j\) is \((3/4+o(1))R_j\). The interval contains a block of \(\gg_\alpha k_j^{\,1-\alpha(\delta-1)}\) consecutive integers with no realized bend. Thus these blocks occur at unbounded multiples of \(m_j\).
\end{theorem}
\begin{proof}
Write \(P=X+Y\), \(D=X-Y\) for the starting chart and keep \(D,Z\) fixed. Choose a positive power \(\varepsilon=v+u\sqrt3\) of \(2+\sqrt3\) congruent to 1 modulo \(2\operatorname{lcm}(12,M)\) in \(\Z[\sqrt3]\). This is effective by the finiteness of the unit group of the corresponding finite ring. With \(v_j+u_j\sqrt3=\varepsilon^j\), set
\[
 P_j=v_jP+6u_j k,\qquad k_j=v_jk+u_jP/2,\qquad
 X_j'=(P_j+D)/2,\quad Y_j'=(P_j-D)/2.
\]
Use \(X_j',Y_j',Z,k_j\) as the new coefficients. The map preserves \(P^2-12k^2=-(D^2+2Z^2)\), has integral inverse obtained by negating \(u_j\), and is the identity on the prescribed residue classes. Hence it preserves primitivity. The cone gives \(|P|<2\sqrt3 k\), with strictness by irrationality. Thus \(k_j\to\infty\), \(P_j=2\sqrt3\,k_j+O_{B_0}(k_j^{-1})\), and \(X_j',Y_j'=\sqrt3\,k_j+O_{B_0}(1)\). The initial circle \(O=(1,1,0,1)\) has bend \(3k_j-P_j<0\) eventually. In these charts the packing is bounded.

The positive seed minimum for large \(j\) is \(3k_j-\max(X_j',Y_j')-|Z|\). All face bend coefficients in \eqref{eq:deltaB} are positive eventually, as \(2>\sqrt3\) and \(4>2\sqrt3\). The only negative seed, \(O\), could yield a smaller positive value only on its first nontrivial step. The positive \(x\)- and \(y\)-square faces fix \(O\). On moving square faces \(2k_j-A_j\cdot\sigma\ge2k_j-O_{B_0}(1)\). On moving triangle faces \(\sigma_x+\sigma_y\le0\), giving at least \(4k_j-O_{B_0}(1)\). The increment on that step is at least \(12k_j-O_{B_0}(1)\). Monotonicity then gives the asserted minimum and its limit. Taking the first sufficiently large \(j\) for which \(m_j>H\) gives coefficient size \(O_{M,B_0}(H+1)\), since \(k_j\) increases geometrically with bounded successive ratio.

To count at larger scales, let \(B_\infty(p,w)=3w-\sqrt3(x+y)\). For every actual circle except \(O\), disjointness gives \(2(x+y)-3w=\eta(v,O)\le-1\). Hence \(B_\infty(v)\ge(3-3\sqrt3/2)w\). Also \(|p|\le\sqrt2\,w\). Uniformly on all these circles,
\begin{equation}\label{eq:compare}
 k_j^{-1}B_j(v)=B_\infty(v)(1+O_{B_0}(k_j^{-1})).
\end{equation}
The real chart \(B_\infty\) is bounded since \(B_\infty(O)<0\). The orientation-preserving subgroup has index two, hence the same limit set and critical exponent as \(G\). It is geometrically finite by the finite-sided reflection construction and non-elementary by the cusp subgroup above. The contact of \(A_0,A_1\) is fixed by the nontrivial parabolic translation in Appendix~\ref{sec:graph}. Its orbit closure is the limit set and misses all open packing disks. By signed permutations, which normalize \(G\), and then by \(G\), every packing circle contains such a limit point. In particular the domain of discontinuity is nonempty. We have \(1<\delta<2\). The lower bound is recorded in \cite[\S9.1]{FSZ}. For the upper bound use the equality of \(\delta\) with the Hausdorff dimension of the limit set \cite[before Def.~1.3]{OS} and \cite[Thm.~E]{Tukia}.

The packing is infinite and has finitely many orbits. Disjointness and boundedness give finitely many circles above any positive radius, hence local finiteness. Take a bounded open disk containing the packing circles and the limit set, with boundary disjoint from both. Since \(\delta>1\), Oh--Shah \cite[Thm.~1.4]{OS} gives an asymptotic \(c_\infty T^\delta\) for the number of circles of radius at least \(1/T\), with \(c_\infty>0\). Discarding the exterior circle changes the count by one for large \(T\). By \eqref{eq:compare} the number of positive circles of \(B_j\) up to \(Y_j\) is asymptotic to \(c_\infty(Y_j/k_j)^\delta\) along \emph{every} sequence \(Y_j/k_j\to\infty\).

At \(2R_j\) this bounds the number of distinct bends by \(O(k_j^{\alpha\delta})=o(R_j)\), whereas Corollary~\ref{cor:classes} counts \(3R_j/4+O(1)\) admissible integers in the window. Its realized bends split it into at most \(1+O(k_j^{\alpha\delta})\) intervals. The longest has the asserted size. Each complete block of 12 consecutive missing integers contains exactly nine admissible ones.
\end{proof}
\subsection{An explicit Pell family}

For \eqref{eq:Bstar} an especially simple family is given by
\[
 v+u\sqrt3=(2+\sqrt3)^{4j+3},\quad
 (X,Y,Z,k)=((3u+1)/2,(3u-1)/2,1,v/2),\quad j\ge0 .
\]
Here \(j=1\) gives \(B_*\). For every \(j\) the exact least positive bend is
\begin{equation}\label{eq:min}
 m_j=3k-X-1=(3v-3u-3)/2.
\end{equation}
Indeed \(X>Y>1\), \(X<v\) and \(X+Y+1<2v\), the last two inequalities following from \(4v^2-(3u+1)^2=3(u-1)^2>0\). All face increments are nonnegative along reduced words. At \(O\) every nontrivial first step adds at least \(6(v-1)\), by the face calculation above with \(D=Z=1\). This exceeds the difference \(m_j-B(O)=Y-1\). The minimum is the seed \((1,0,1,1)\). The recurrence multiplier \(97+56\sqrt3\) shows that \((X,Y,Z,k)\equiv(11,10,1,1)\bmod12\) for every term. The first three minima are \(15,3195,620\,103\). The numbers of admissible integers strictly below them are \(11,2396,465\,077\), respectively.

\subsection{A quadratic scale for omissions in every bounded chart}
Write \(-K\) for the exterior bend. Each positive circle of bend \(b\) has area \(\pi/b^2\). Disjointness gives both
\begin{equation}\label{eq:area}
 \#\{C:0<B(C)\le Y\}\le (Y/K)^2,\qquad
 \sum_{b\in\mathcal B_B,\ b>0} b^{-2}\le K^{-2}.
\end{equation}
The first inequality alone proves the conclusion on long gaps in Theorem~\ref{th:gaps} for \(0<\alpha<1\).
\begin{cor}\label{cor:area}
Every bounded primitive chart with \(K\ge17\) omits an admissible integer in \((3K^2/16-24,\,3K^2/8-48]\) and one in \((x,2x]\) for \(x=3K^2/8-30\).
Write \(S=3K^2/4\). For \(0\le x<S-12\), there is an admissible omission in the explicit interval
\[
 \left(x,\frac{S(x+12)}{S-x-12}\right].
\]
For every \(K\ge4\) there is also an admissible omission strictly greater than \(S-12\). In particular any cutoff \(Y_0\ge0\) beyond which all admissible integers occur satisfies \(Y_0>S-12\).
\end{cor}
\begin{proof}
There are nine admissible residues per period of 12. For real \(Y>0\), the number of admissible omissions in \((Y/2,Y]\) is at least \(3Y/8-9-(Y/K)^2\), by \eqref{eq:area}. With \(Y=3K^2/8-48\) this lower bound is \(9-2304/K^2>0\). Taking \(Y=3K^2/16\) also gives at least \(9K^2/256-9\) distinct omissions in \((3K^2/32,3K^2/16]\).

For \(0\le x\) and \(y\ge x+12\), put \(m=\lfloor (y-x)/12\rfloor\). On each of the first \(m\) blocks the nine admissible integers contribute at least nine times the reciprocal square of the right endpoint. Comparison with the integral of the decreasing reciprocal-square function gives
\[
 \sum_{\substack{x<n\le y\\ n\in\mathcal A_B}}n^{-2}
 \ \ge\ 9\sum_{j=1}^{m}(x+12j)^{-2}
 \ >\ \frac34\left(\frac{1}{x+12}-\frac{1}{y}\right).
\]
For \(x=3K^2/8-30\), \(y=2x\), the last expression exceeds \(K^{-2}\) whenever \(x>60\), in particular for \(K\ge17\). For any \(0\le x<S-12\), the displayed choice \(y=S(x+12)/(S-x-12)\) gives equality of the rightmost expression with \(K^{-2}\). In both cases \eqref{eq:area} forces an omission. Summing the full blocks to infinity gives the strict lower bound \(3/(4(x+12))\) for the admissible tail. At \(x=S-12\ge0\) this is \(K^{-2}\), so an omission lies above \(S-12\). If \(S<12\) the assertion about \(Y_0\ge0\) is immediate.
\end{proof}

\subsection{Integral poles and bounded exterior curvature}\label{sec:poles}
\begin{prop}\label{prop:poles}
Every integral chart is bounded or has two parallel packing lines. In primitive scale there is a single strip chart up to Euclidean isometry and symmetry of the packing. For each \(K\ge1\) the bounded primitive charts of exterior curvature \(-K\) have only finitely many curvature spectra. They can be enumerated effectively.
\end{prop}
\begin{proof}
The pole is the future integral null vector \(P=(A,2k)\). Apply \eqref{eq:reflection} to \(P\) whenever a face height is negative. The last coordinate decreases strictly and stays positive, since each reflection preserves the future cone. At a terminal pole order the spatial absolute values as \(X'\ge Y'\ge Z'\) and denote the last coordinate by \(w\). The terminal inequalities are \(X'\le w\), \(X'+Y'+Z'\le2w\). If \(X'+Y'>3w/2\), the seed on the first two signed coordinates pairs positively with \(P\), so has negative bend. If \(X'+Y'\le3w/2\), the partial-sum argument in Theorem~\ref{th:owner} bounds \(X'^2+Y'^2+Z'^2\) by \(3w^2/2\). Equality is forced by nullity. Equality of the integrals of the continuous nonnegative differences \(\sum(v_i-s)_+\) implies equality of the two ordered triples, by their breakpoints. Thus \((X',Y',Z')=(w,w/2,w/2)\). This is the direction of the tangency of an initial edge. It gives two parallel lines and, after a signed permutation and primitive normalization, \(B=3w-2x-y-z\). Reframing by \(G\) preserves the packing. Charts sending the same pole to infinity differ by a Euclidean similarity, whose scale in primitive units is fixed.

For a bounded chart send its exterior circle to \(A_0\). The pair \((-K,Q_{-K})\) determines the functional \(B\), since the three coefficient vectors of \(W(r,s)\) span \(A_0^\perp\) and \(A_0\) has norm one. The positive integral binary form \(Q_{-K}\) has discriminant \(-24K^2\). There are finitely many such forms up to \(\SL_2(\Z)\), including imprimitive forms. Indeed, for a reduced form \([a,b,c]\), \(|b|\le a\le c\) gives \(a\le\sqrt8\,K\). The index-12 subgroup \(\Gamma^0(6)\) splits each equivalence class into at most 12 orbits, and every such variable change is realized at \(A_0\). Enumerate reduced forms and a coset transversal, solve the linear equations for \(B\), and retain the positive-time primitive integral cone solutions. This proves finiteness and the asserted algorithm.
\end{proof}

\begin{cor}\label{cor:outer}
At exterior bend \(-K\) the number of distinct primitive spectra is \(O_\epsilon(K^{1+\epsilon})\). If \(m\) is the least positive bend, then
\[
 K+1\le m\le (1+\sqrt8)\,K .
\]
For every \(K\ge1\) some primitive packing has exterior bend \(-K\) and least positive bend precisely \(K+1\).
\end{cor}
\begin{proof}
A reduced form in the proof of Proposition~\ref{prop:poles} has shape \([u,2h,v]\), with \(u\le\sqrt8 K\), \(|2h|\le u\), and \(h^2\equiv-6K^2\bmod u\). Each possible \(h\) fixes \(v\). The number of roots modulo \(u\) is at most \(4^{\omega(u)}\sqrt{\gcd(u,6K^2)}\). To see this, at a prime power divide out the common even valuation if the right side is nonzero, then use the at most four square roots of a unit. If the right side vanishes the assertion is immediate. Each root class supplies at most two representatives. For \(U=\lfloor\sqrt8K\rfloor\),
\[
 \sum_{u\le U}\sqrt{\gcd(u,6K^2)}
 \le \sum_{\substack{d\mid6K^2\\d\le U}}\sqrt d\,\lfloor U/d\rfloor
 \le U\,\tau(6K^2).
\]
The divisor bound, \(4^{\omega(u)}\ll_\epsilon u^\epsilon\), and the fixed index 12 give the count.
The leading coefficient of a reduced form is \(Q_{-K}(r,s)\) at some primitive column. Its actual circle has bend \(K+Q_{-K}(r,s)/\gcd(r,6)\le(1+\sqrt8)K\). Disjointness and integrality give the lower bound. To attain it put \(k=K^2+K+1\) and \((X,Y,Z)=(2k-1,k-K,k+K+1)\). These solve the cone equation and two adjacent seed bends are \(-K,K+1\). Consecutive bends force primitive scale.
\end{proof}

In the primitive strip the positive bends tangent to either specified boundary line form exactly
\[
 \{s^2:(s,6)=1\}\ \cup\ \{2s^2:3\nmid s\}\
 \cup\ \{3s^2:2\nmid s\}\ \cup\ \{6s^2:s\ge1\},\qquad s>0 .
\]
At \(A_0\) the standard chart has \(Q_0(r,s)=6s^2\). For each \(e\mid6\), the positive bends of weight \(e\) are \(6s^2/e\) with \((s,e)=1\). Choose \(r=e\) for the converse. The symmetry interchanging the two lines gives the other boundary. In fact every positive bend anywhere in the strip has infinite multiplicity. The cusp stabilizer contains the parabolic \(r/s\mapsto r/s+6\). It fixes the common point at infinity of the two lines and acts on the Euclidean chart by a nonzero translation. Its iterates give distinct copies of every finite circle.

The proposition gives an equivalent variant of the fixed-packing question. It suffices to find some \(K_0\) such that arbitrarily large admissible integers are missing from primitive packings with exterior curvature of magnitude at most \(K_0\), allowing also the single strip class. Conversely any single packing with infinitely many omissions supplies such a bound. The implication from a family to a single packing is the pigeonhole principle applied to Proposition~\ref{prop:poles}. The families in Theorem~\ref{th:gaps} have unbounded exterior curvature.

\subsection{A uniform count for moving poles}

Let \(C_B(Y)\) count all positive circles of bend at most \(Y\), with multiplicity. Among the neighbors of the exterior circle choose one of minimum bend \(K+u\). The reduction in Corollary~\ref{cor:outer} gives \(1\le u\le\sqrt8\,K\). The parameter \(u\) measures how close this neighbor comes to filling the exterior disk.

\begin{theorem}\label{th:uniform}
For every bounded primitive integral chart with exterior bend \(-K\) and every \(Y>K\),
\begin{equation}\label{eq:uniform}
 C_B(Y)\ll 1+\frac K u\left(\frac{(Y-K)u}{K^2}\right)^\delta ,
\end{equation}
with an absolute implied constant. There is no bend strictly between \(K+u\) and \(K+K^2/u\) when \(u<K\). Put
\[
 F_B=\frac{K^{\,2+1/(\delta-1)}}{u},\qquad F_0=K^{\delta/(\delta-1)}.
\]
For either \(F=F_B\) or \(F=F_0\), there is an absolute constant \(c_*>0\) such that, for all sufficiently large \(K\), at least a constant times \(F\) admissible integers in \([c_*F,2c_*F]\) are missing. More generally, as \(R\to\infty\) with \(R=o(F_B)\), the number missing in \([R,2R]\) is \((3/4+o(1))R\), and the interval contains a block of
\[
 \gg\min\{R,(F_B/R)^{\delta-1}\}
\]
consecutive integers with no bend.
\end{theorem}

\begin{proof}
Put the ordered pair at \(A_0,A_1\) of Section~\ref{sec:model} and let \(P=(X,Y',Z,2k)\) be the null pole in this frame, with \(Y'\) denoting the second spatial coefficient. Use the coordinates
\[
 \beta=3w-2x-y-z,\qquad L=x-y-z,\qquad J=y-z .
\]
For every other circle \(v\), disjointness gives \(-\beta-J=\eta(v,A_0)\le-1\) and \(-\beta+J=\eta(v,A_1)\le-1\). Thus \(\beta\ge1\) and \(|J|\le\beta-1\). For the pole one has \(\beta(P)=u,\ J(P)=-2K-u\). Expanding the form gives
\[
 \eta(v,v)=-2w\beta+\beta^2/3+2L^2/3+J^2 .
\]
Use \(\eta(P,P)=0\) and \(\eta(v,v)=1\) to eliminate the two time coordinates. Polarization yields
\begin{equation}\label{eq:difference}
\begin{aligned}
 B(v)&=-\tfrac12\eta(P,v)\\
 &=\frac{u\beta}4\left[
 \frac23\left(\frac L\beta-\frac{L(P)}u\right)^2+
 \left(\frac J\beta-\frac{J(P)}u\right)^2-\frac1{\beta^2}\right]\\
 &\ge K+\frac{K^2\beta}u+\frac{u\beta}6
       \left(\frac L\beta-\frac{L(P)}u\right)^2 ,
\end{aligned}
\end{equation}
since \(J/\beta-J(P)/u\ge1/\beta+2K/u\). This already gives the stated empty interval.

The parabolic \(T=R_{S_x^+}R_{T_{+++}}\) of Appendix~\ref{sec:graph} fixes the pair and sends \(L/\beta\) to \(L/\beta+6\), preserving \(\beta,J\). Take one representative from each orbit with \(0\le L/\beta<6\). On these representatives the norm identity gives \(w\ll\beta\). There are \(O(H^\delta)\) such representatives with \(\beta\le H\), for \(H\ge1\). Indeed, in the same fixed bounded reference chart, say \(B_*\), all their absolute bends are \(O(H)\) since \(|p|\le2w\). The fixed-chart estimate of Oh and Shah \cite[Thm.~1.4]{OS} used in Theorem~\ref{th:gaps} applies, with at most one extra exterior circle. The constant is independent of the moving pole.

Set \(Z_0=(Y-K)u/K^2\). By \eqref{eq:difference} only representatives with \(\beta\le Z_0\) contribute, and each contributes at most
\[
 1+O\left(\sqrt{(Y-K)/(u\beta)}\right)
\]
translates, regardless of the location of \(L(P)/u\). For \(Z_0\ge1\) dyadic summation gives the bound
\[
 \ll Z_0^\delta+\sqrt{(Y-K)/u}\,Z_0^{\delta-1/2}
 \ll (K/u)Z_0^\delta ,
\]
using \(u\le\sqrt8 K\). For \(Z_0<1\) none contributes. Counting the marked neighbor separately proves \eqref{eq:uniform}.

In particular \(C_B(Y)\ll 1+Y(Y/F_B)^{\delta-1}\), also for \(0<Y\le K\) by disjointness. Since \(F_B\ge F_0/\sqrt8\), the same bound holds with \(F_0\). There are \(3R/4+O(1)\) admissible integers in \([R,2R]\) by Corollary~\ref{cor:classes}. For \(R=c_*F\) choose \(c_*\) sufficiently small that the upper bound for \(C_B(2R)\) is less than \(R/2\) for large \(K\). For \(R=o(F_B)\) the count is \(o(R)\), and partitioning at the realized integers gives the asserted block length.
\end{proof}

The exponent \(\delta/(\delta-1)\) exceeds two. The charts attaining \(K+1\) in Corollary~\ref{cor:outer} have \(u=1\), hence \(F_B=K F_0\) and an explicit empty interval \((K+1,K+K^2)\). The limit in Theorem~\ref{th:uniform} varies the packing. It does not give arbitrarily large missing integers in one fixed chart.

\section{Integral disks and exact certificates}\label{sec:disks}
Set \(\mathcal D=\{v\in\Z^4:\eta(v,v)=1,\ w\ge1\}\). In a bounded integral chart let \(O\) denote its exterior circle and \(B(O)=-K\). At height \(n>K\) the set of candidate disks is
\begin{equation}\label{eq:cand}
 \mathcal L_n=\{v\in\mathcal D:B(v)=n,\ \eta(v,O)\le-1\}.
\end{equation}
The last inequality says the positive disk lies inside the outer boundary. In a plane of curvature scale \(1/r\), two positive disks of bends \(0<b<n\) satisfy
\[
 n^2+b^2-2nb\,\eta(V,U)=n^2b^2\,|\operatorname{center}(V)-\operatorname{center}(U)|^2.
\]
This follows by stereographically projecting their normalized circle equations, or by expanding the inversive distance. Thus the smaller disk lies in the larger exactly when \(\eta(V,U)\ge1\), with equality at internal tangency.

\begin{theorem}\label{th:owner}
In every bounded integral cuboctahedral chart the maximal disks among the oriented spherical disks of \(\mathcal D\) are exactly the packing disks. Each nonmaximal disk is contained in a unique packing disk. For \(V\in\mathcal L_n\) nonmaximal, let \(b\) be the bend of this disk. In primitive scale one has \(q(b-K)\le n-K\) with the following choices.
\[
\begin{array}{cl}
q&\text{conditions on the candidate}\\ \hline
2&\text{none in addition to \eqref{eq:cand}},\\
7&p_V\bmod6\text{ is a seed label and }w_V\equiv1\bmod4,\\
13&\text{the preceding conditions, }n\text{ odd and }n\equiv B(\text{seed})\bmod12.
\end{array}
\]
At a height \(n>K\), first impose the candidate conditions of an applicable row. Then \(r_B(n)\) is exactly the number of these candidates having no \(U\in\mathcal L_b\) with \(K<b\le K+(n-K)/q\) and \(\eta(V,U)\ge1\). All positive heights are allowed in the first two rows. At content \(g\) one may apply the parity row to the divided bends.
\end{theorem}
\begin{proof}
If some face height is negative, reflect to decrease \(w\). The new \(w\) remains positive. Indeed \(w\) is odd. For \(w\ge3\) the lower bounds from the two types of faces are \(5w-4\sqrt{(3w^2+1)/2}>-1\) and \(17w-8\sqrt{(9w^2+3)/2}>-1\). For \(w=1\) we are at a seed. At a terminal vector, write \(X'\ge Y'\ge Z'\ge0\) for the ordered absolute coordinates. Then \(X'\le w\) and \(X'+Y'+Z'\le2w\). If \(X'+Y'\le3w/2\), each leading partial sum is bounded by the corresponding one for \((w,w/2,w/2)\). Hence \(\sum_i (|p_i|-s)_+\le(w-s)_++2(w/2-s)_+\) for \(s\ge0\), by taking maxima of leading partial sums minus their length times \(s\). Integration would give \(2|p|^2\le3w^2\), a contradiction. The signed seed \(U_0\) on the largest two coordinates satisfies \(\eta(v,U_0)=2(X'+Y')-3w\ge1\). The spherical radius is \(\arcsin((1+3w^2)^{-1/2})\). The center-angle formula then puts the disk inside the seed disk. The inclusion is proper for \(w>1\), with internal tangency allowed. Undoing the reflections preserves oriented inclusion. Packing interiors are disjoint, giving uniqueness. It also follows that any integral disk containing an actual disk must coincide with it.

For a nonactual candidate inside the outer boundary, its containing packing disk is positive and has \(K<b<n\). Equality \(b=K\) would require the inverse-oriented outer circle, whose vector has negative \(w\). This disk has the least bend among all integral disks strictly containing the candidate, by uniqueness. To see that \(\mathcal L_n\) is finite at fixed height, recall that \(P=(X,Y,Z,2k)\) is null and \(B=-\eta(P,\cdot)/2\). The vector \(V+(n/K)O\) belongs to the positive semidefinite space \(P^\perp\). Thus \(-(n^2+K^2)/(2nK)\le\eta(V,O)\le-1\). Fixing the inner products with \(P,O\) leaves a bounded ellipse in the positive definite orthogonal complement of their span.

Put \(\lambda=\eta(V,U)\). If \(\lambda>1\), the center identity gives \(n/b\ge \lambda+\sqrt{\lambda^2-1}>2\). In the labeled rows, \(\lambda\bmod12\in\{1,5,7,9,11\}\) by the seed dot products. At \(\lambda=5\) the labels are opposite. Take \(U\) to \((1,1,0,1)\) by a reflection word and a signed permutation. \(V=(x,y,z,w)\) then has label \((-1,-1,0)\). The norm and the equation \(2(x+y)-3w=5\) give
\[
 4(x-y)^2+8z^2=3(w-5)^2-96 ,
\]
which would force a square congruent to 2 modulo 3 after reducing modulo 9. Thus \(\lambda>1\) in these rows implies \(n/b\ge7+\sqrt{48}>13\).

If \(\lambda=1\), \(V-U\) is a nonzero null vector orthogonal to \(U\). Since \(B(V-U)>0\) it is future pointing. The primitive-ray description of Section~\ref{sec:model} yields \(V-U=t(U+Z_0)\) with \(t\ge1\) integral and \(Z_0\) an actual neighbor of \(U\). Write \(c=B(Z_0)\ge-K\). Then \(n-K\ge(1+t)(b-K)\). In the labeled rows \(\lambda=1\) forces the same label for \(V,U\). Their spatial difference is \(6d\) and the square of their time difference is \(24|d|^2\). Hence \(6\mid t\). In the odd row \(n-b=t(b+c)\equiv0\bmod12\). \(c\) is even and \(b\) odd, so also \(4\mid t\). This proves the three bounds. Every actual circle of the indicated height passes the label tests. No smaller-bend integral disk can contain it, by the first part of the proof.
\end{proof}

If the label in a labeled row cannot touch the exterior, then \(c>0\) whenever that label agrees with \(U\). In those rows the bounds sharpen to \(qb<n\). In general equality is attained at arbitrarily high bends for each applicable exterior-adjacent label. Take any actual positive \(U\) of that label tangent to \(O\). The stabilizer of \(O\) contains a conjugate of \(\Gamma(6)\), and its orbit of \(U\) contains infinitely many distinct neighbors (a transvection with a different fixed cusp suffices). Their bends \(b_j\) are unbounded by disjoint areas. For \(t=q-1\) put \(V_j=(1+t)U_j+tO\). Its norm is one, \(\eta(V_j,U_j)=1,\ \eta(V_j,O)=-1\), and \(n_j-K=q(b_j-K)\). Its spatial and time residues pass the corresponding tests when \(t=6,12\). Its odd bend has the correct label when \(t=12\). Thus the bounds concern individual disks, including heights at which other disks may be actual.

In \(B_*\), for example, the word \(R_{T_{+++}}R_{S_y^+}\), acting on the rightmost factor first, fixes \(O\). On its iterates of \((1,0,1,1),(1,0,-1,1),(0,1,-1,1)\) the bends are respectively \(12\,156j^2+8100j+3195,\ 36\,468j^2-12j+3197,\ 24\,312j^2-8112j+3198\). Substitution at \(j=0,1,2\) suffices since the matrix minus the identity has cube zero. Thus both odd classes \(3,5\bmod12\) and an even label give equality examples. For the odd class \(1\bmod12\) the label \((-1,0,1)\) cannot touch \(O=(1,1,0,1)\), by \(\eta\bmod6\), and \(13b<n\).

\section{Numerical evidence and a finite-exception conjecture}\label{sec:numerics}
\begin{conjecture}\label{conj:finite}
In every primitive integral cuboctahedral packing, all but finitely many admissible positive integers occur as curvatures.
\end{conjecture}
Fuchs, Stange and Zhang formulated a finite-exception prediction for individual circle orbits \cite[Conj.~1.5]{FSZ}. Haag, Kertzer, Rickards and Stange proved that the Apollonian local-global conjecture fails for infinitely many primitive integral packings \cite[Thm.~1.3]{HKRS}. In fact, for every primitive Apollonian packing outside two specified types, it fails in at least one admissible residue class \cite[Cor.~2.6]{HKRS}. Conjecture~\ref{conj:finite} concerns the union of the 12 vertex orbits in a cuboctahedral packing. By Proposition~\ref{prop:poles} it is equivalent to the following uniform assertion. For each \(K_0\), one bound on the missing admissible integers works for all bounded primitive charts with \(K\le K_0\) and for the unique primitive strip. The charts with \(u=1\) in Theorem~\ref{th:uniform} force such a bound to be at least of order \(K_0^{2+1/(\delta-1)}\) for large integral \(K_0\). An individual orbit may have additional omissions supplied by other orbits. Corollary~\ref{cor:nosquare} rules out the omission of an entire compatible square family even in a single orbit. The analogous question for fourth powers remains open.

The computations below address the least witness in a prescribed orbit and residue, a question for which Theorem~\ref{th:main} gives no explicit cutoff.

\subsection{Enumerating all small exterior curvatures}
Use the terminal pole of Proposition~\ref{prop:poles}. Order its spatial coordinates \(X\ge Y\ge Z\ge0\) by signed permutations, and write \(X+Y=3k+K\). The chamber inequalities give
\[
 s=k-K,\qquad 0\le D=X-Y\le s,\qquad 0\le Z\le s.
\]
The cone equation becomes \(D^2+2Z^2=3s^2-4K^2\). Put \(u=s-D\) and \(v=s-Z\). Then \(u(2s-u)+2v(2s-v)=4K^2\). Since \(u+2v\ge1\), we obtain \(1\le s\le4K^2\). Conversely it suffices to scan \(0\le Z\le s\) in this range, test whether \(3s^2-4K^2-2Z^2=D^2\), and retain solutions for which \(D\le s\), \(X,Y=(3k+K\pm D)/2\) are integers in order, \(Y\ge Z\), and \(\gcd(X,Y,Z,k)=1\).

These are distinct representatives modulo the face reflections and signed coordinate permutations. Starting from a terminal pole, discard any initial reflections that fix it. After the first positive step of a reduced word the last-used face has negative height and every other face has positive height. The height induction in Section~\ref{sec:model} applies verbatim to the pole. No second terminal pole can occur. Signed permutations normalize the reflections, so ordering the coordinates leaves a single terminal representative. We make no assumption that inequivalent charts have different integer spectra.

For \(K=1,\ldots,8\) the numbers of representatives are \(1,2,2,3,2,8,2,5\), respectively. We number them by increasing \((K,k,Z)\). All coordinates are given in Table~\ref{tab:allcharts}.

For \(d=2,4\) and \(c\ge1\), write \(R_{c,d}=\{cj^d\bmod12:0\le j<12\}\). A residue is compatible if it belongs to \(R_{c,d}\) and is admissible in the chart. For a seed \(V\) of bend \(t\) put \(L_V=\{r\bmod12:r\equiv t\bmod d_t\}\), using \eqref{eq:introlocal}. Its orbit is compatible if \(R_{c,d}\cap L_V\ne\varnothing\). These conditions are defined without a height cutoff.

\begin{prop}[Power families in the 25 charts]\label{prop:survey}
In each chart a witness is a circle of bend \(cn^d\le H\) with integer \(n\ge2\). Each entry below is the largest \(C\) for which every \(1\le c\le C\) has all the witnesses specified by its row, in every one of the 25 charts.
\[
\begin{array}{@{}lrrrr@{}}
\toprule
 &\multicolumn{2}{c}{H=10^6}&\multicolumn{2}{c}{H=10^7}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
\text{Required witnesses} & d=2 & d=4 & d=2 & d=4\\
\midrule
\text{One in the packing}                 &28\,944&782&626\,394&22\,714\\
\text{One in each compatible residue}     &2749&9&76\,728&901\\
\text{One in each compatible orbit}       &832&0&19\,654&108\\
\text{One for each pair }(GV,r),\ r\in R_{c,d}\cap L_V
                                           &589&0&16\,357&57\\
\bottomrule
\end{array}
\]
In the last row the same circle must lie in \(GV\) and have bend congruent to \(r\) modulo 12. For \(d=2\), every witness in the table gives infinitely many distinct bends \(cn^2\) in its own vertex orbit and bend residue class, with the root in the original class modulo 12.
\end{prop}
\begin{proof}[Proof]
At each seed start a traversal of its orbit by the 14 faces of Section~\ref{sec:model}. From a vector \(v\) of bend \(b\), follow a face with \(h_f(v)>0\) if
\[
 b'=b+6h_f(v)(2k\ell_f-X\sigma_x-Y\sigma_y-Z\sigma_z)\le H .
\]
The chamber inequalities make all increments nonnegative. The traversal includes positive-height reflections with zero bend increment. The unique decreasing face gives completeness, and disjoint areas give finiteness. For each positive bend \(b\le H\), record the set of seeds from which it was reached. For each \(c\) and each \(n\ge2\) with \(cn^d\le H\), collect those seed sets by \(cn^d\bmod12\). Comparing their unions and their separate entries with \(R_{c,d}\) and \(L_V\) gives the four rows. The enumeration checks every coefficient up to the first failure. Appendix~\ref{sec:data} specifies the recursion and the independent checks.

For \(d=2\), Corollary~\ref{th:poly} at a witnessing root \(n\), with \(M=12\), gives \eqref{eq:many} in its own root class, even with the original four coordinates retained modulo \(12\). For fixed \(\epsilon\) one implied constant suffices over this finite list. Corollary~\ref{cor:nosquare} gives infinitude for every compatible progression of roots independently of this enumeration.
\end{proof}

For \(d=4\) the table gives finite witnesses only. In the terminology of \cite[Def.~2.2]{HKRS}, one witness already excludes a whole-family obstruction for that coefficient. The rows imposing a residue also test the admissible odd classes.

Several boundary cases illustrate the quantifiers. In chart~18, \(28\,945\,n^2\) first occurs at \(n=6\), with bend \(1\,042\,020\). In chart~24, \(783\,n^4\) first occurs at \(n=6\), with bend \(1\,014\,768\). The zero in the quartic orbit row at \(10^6\) already has a witness to failure at \(c=1\). Indeed the orbit of \((0,-1,1,1)\) in chart~8 first realizes a positive fourth power at \(36^4=1\,679\,616\).

The separate orbit and residue tests can both succeed when their joint test fails. Take \(c=16\,358\) in chart~25 and \(V=(1,-1,0,1)\), of bend \(156\). At \(n=3\) another orbit realizes the bend \(147\,222\equiv6\bmod12\), and at \(n=6\) it gives \(588\,888\) in \(GV\). Through \(10^7\) the only roots giving residue 6 are \(3,9,15,21\). None of their four bends occurs in \(GV\).

\subsection{Longer searches in all 25 charts}
For each chart, Table~\ref{tab:deep} gives the search limit \(H\), the number \(M_H\) of missing admissible positive integers through \(H\), and the largest of these, \(F_H\). All searches reach \(10^7\), and three reach \(10^8\). In every row \(16F_H<5H\), so every admissible integer in \((5H/16,H]\) was represented. Table~\ref{tab:allcharts} gives the corresponding counts at the common cutoff \(10^6\).

\begin{table}[H]
\centering\small
\caption{Search limits and missing admissible bends for all 25 reduced charts. Chart coordinates are in Table~\ref{tab:allcharts}.}\label{tab:deep}
\begin{tabular}{@{}rrrr@{\qquad}rrrr@{}}
\toprule
Chart&\(H\)&\(M_H\)&\(F_H\)&Chart&\(H\)&\(M_H\)&\(F_H\)\\
\midrule
1 & \(10^7\) & \(149\) & \(18\,980\) & 14 & \(3\times10^7\) & \(11\,443\) & \(3\,432\,058\) \\
2 & \(10^7\) & \(273\) & \(41\,027\) & 15 & \(10^7\) & \(2716\) & \(753\,010\) \\
3 & \(10^7\) & \(331\) & \(48\,532\) & 16 & \(3\times10^7\) & \(11\,658\) & \(6\,206\,200\) \\
4 & \(10^7\) & \(202\) & \(25\,600\) & 17 & \(3\times10^7\) & \(15\,106\) & \(7\,229\,290\) \\
5 & \(1.5\times10^7\) & \(1425\) & \(294\,740\) & 18 & \(3\times10^7\) & \(23\,766\) & \(8\,004\,920\) \\
6 & \(3\times10^7\) & \(626\) & \(237\,230\) & 19 & \(10^7\) & \(4301\) & \(1\,075\,690\) \\
7 & \(10^7\) & \(3433\) & \(1\,864\,660\) & 20 & \(10^8\) & \(44\,550\) & \(14\,197\,700\) \\
8 & \(10^7\) & \(5078\) & \(1\,427\,030\) & 21 & \(10^7\) & \(6687\) & \(1\,653\,260\) \\
9 & \(10^7\) & \(6139\) & \(1\,149\,370\) & 22 & \(10^7\) & \(6129\) & \(1\,178\,540\) \\
10 & \(3\times10^7\) & \(11\,961\) & \(3\,094\,630\) & 23 & \(10^7\) & \(6766\) & \(1\,282\,084\) \\
11 & \(10^7\) & \(2221\) & \(329\,710\) & 24 & \(10^8\) & \(45\,857\) & \(23\,720\,815\) \\
12 & \(10^7\) & \(2454\) & \(622\,055\) & 25 & \(10^8\) & \(72\,480\) & \(31\,210\,355\) \\
13 & \(10^7\) & \(2370\) & \(955\,570\) &  & & &  \\
\bottomrule
\end{tabular}
\end{table}

Raising the cutoff from \(10^6\) to \(3\times10^6\) adds 667 admissible omissions in chart~18 and 3562 in chart~24. The largest omissions through \(3\times10^6\) were \(2\,999\,290\) and \(2\,997\,986\). In chart~25 the count increased from \(72\,378\) at \(10^7\) to \(72\,480\) at \(10^8\). Its last observed omission, \(31\,210\,355\), is the largest in all 25 searches. These comparisons concern the intervals actually enumerated. Conjecture~\ref{conj:finite} remains open.

\begin{figure}[H]
\centering
\includegraphics[width=0.94\linewidth]{figures/omissions.pdf}
\caption{Cumulative admissible omissions in the three charts searched to \(10^8\) and in charts~1, 6 and 18. Both axes are logarithmic. Counts are sampled at logarithmically spaced cutoffs and at each last observed omission. A dot marks the final cutoff.}\label{fig:omissions}
\end{figure}

\appendix
\section{A signed tangent-pair criterion}\label{sec:edge}
Here the normalization can be chosen to realize two prescribed bends. Once realizability is known, \eqref{eq:chart} constructs a witnessing packing.
\begin{prop}
Let \(a,b\in\Z\), \(N=a+b>0\). For each \(p\mid N\) put \(s=v_p(N)\), \(j=v_p(a)\) and \(v_p(0)=+\infty\). An ordered tangent pair of bends \(a,b\) occurs in some primitive normalization if and only if it passes the local tests below.
\[
\begin{array}{ll}
p=2,3 & s=2j\quad\text{or}\quad s<2j\ \text{and }s\text{ is odd},\\
p\ge5,\ (\frac{-6}{p})=-1 & s\text{ is even},\ s\le2j,\\
p\ge5,\ (\frac{-6}{p})=1 & s\text{ is even}\quad\text{or}\quad s\ge2j .
\end{array}
\]
For \(N\le0\) the only realizable pair is \((0,0)\). Prescribed content \(g\) is handled by dividing both bends by \(g\), which must divide them. In particular the list includes inner tangencies to a negative outer circle and tangencies to lines.
\end{prop}
\begin{proof}
Every ordered tangent pair admits the marking in Section~\ref{sec:model}. From \(a=3k-X-Z,\ b=3k-X-Y\) and the cone equation, \(w=2k-X-N\) satisfies \(2Nk=2(a^2+ab+b^2)+4Nw+3w^2\), so \(w=2t\) is even. All solutions are
\begin{equation}\label{eq:pairs}
 k=b+4t+(a^2+6t^2)/N,\quad
 X=2k-N-2t,\quad Y=k+a+2t,\quad Z=k+b+2t .
\end{equation}
Divisibility by \(N\) ensures integrality, and \(2Nk=(N+2t)^2+(a+2t)^2+(b+2t)^2>0\). Formula~\eqref{eq:form} proves the zero-sum and negative-sum assertions, with two lines exhibited in the standard strip.

It suffices to arrange \(v_p(a^2+6t^2)=s\) at each \(p\mid N\). If \(p\mid a,b,t\), primitivity requires \(p\nmid k\), which is precisely equality of valuations in \eqref{eq:pairs}. Conversely this equality prevents \(p\) from being a common divisor of the four coefficients. If \(p\mid a,b\) and \(p\nmid t\), divisibility forces \(p=2,3\) with valuation one, and equality of valuations suffices for primitivity (at 2 it makes \(k\) odd). An odd \(p\mid k,X,Y,Z\) would in particular divide \(a,b,t\) by \eqref{eq:pairs}. At 2 dividing all coefficients would again require even \(k\). If \(p\nmid a\) and divisibility is possible, \(p\ge5\) and the root is simple, so its next digit can be chosen to make the valuation exact. Choices for different primes combine by the Chinese remainder theorem. This proves the equivalence for existence.

For \(p=2,3\) the valuation of the numerator is \(\min(2j,1+2v_p(t))\), whose two arguments have opposite parity when finite. At an inert prime it is \(2\min(j,v_p(t))\). At a split prime unequal input valuations give the same minimum, and for \(v_p(t)=j<\infty\) lifting a simple root after division by \(p^{2j}\) gives every larger value. Valuation \(2j\) is also attained by taking \(v_p(t)>j\). The case \(a=0\) follows directly from \(6t^2\). These are the stated tests.
\end{proof}

\section{Paths through coprime tangent bends}\label{sec:graph}
In a primitive chart join positive circles by an edge when they are tangent and their bends are coprime. The argument below also allows all nonzero bends. Shi et al.\ use coprime paths for the octahedral packing \cite[Lemma~3.14 and Cor.~3.16 of the preprint]{Shi}. Even--even tangencies in the cuboctahedral case have two different shortest detours.
\begin{prop}
The graph is connected. For tangent even bends the distance is two if their divisibility by 3 agrees, and four if it differs. For an odd and an even tangent bend that are not coprime the distance is three except possibly when 3 divides the odd bend alone. In that case the distance is at most seven.
\end{prop}
\begin{proof}
Mark the edge with endpoints \(A_0,A_1\), with bends \(a,b\ne0\), \(\Sigma{}=a+b>0\). The stabilizing translation \(T=R_{S_x^+}R_{T_{+++}}\) fixes both endpoints. Use the strip coordinates \(\beta=3w-2x-y-z,\ L=x-y-z,\ J=y-z\). A direct multiplication gives
\[
 (\beta,L,J,w)\longmapsto
 (\beta,L+6t\beta,J,w+4tL+12t^2\beta)
\]
under \(T^t\). At a finite null point \(\xi\), put \(y(\xi)=(1+J(\xi)/\beta(\xi))/2\). The pole of the chart has \(y=a/\Sigma{}\). This ratio is invariant under \(T^t\).

We first translate a seed path of at most four edges, excluding \(A_0A_1\), whose edge contact points \(V+V'\) all have ratio different from \(a/\Sigma{}\). Then a single \(t\) makes the bends of every adjacent pair coprime away from 6. To see this, the polynomials \(B(T^tV),B(T^tV')\) have no common complex root. Two adjacent seed vectors are independent and span a plane with radical \(\langle V+V'\rangle\). Their orthogonal complement has the same radical and its quotient by that line has dimension one and nonzero norm. The only orthogonal null line is therefore their contact line. A common root would move this line to the pole, contrary to the ratios. By a polynomial B\'ezout identity only finitely many primes can divide both values. At each \(p\ge5\) the same linear algebra applies, and the pole is nonzero modulo \(p\). The projective \(T\)-orbit of the contact point has length \(p\). Indeed if \(\beta\ne0\) use its \(L\)-coordinate. If \(\beta=0,L\ne0\) use \(w\). A null point with \(\beta=L=0\) is the point at infinity, as follows from the norm equation. No other seed edge reduces to it since its contact vector has last coordinate two and spatial coordinates a signed permutation of \((2,1,1)\). Thus each edge rules out at most one \(t\bmod p\), and at most four are ruled out in all. Apply the Chinese remainder theorem to the finite list. We may take \(t\) large enough for all interior bends to be positive since each has leading coefficient \(6\beta \Sigma{}>0\).

Omit final coordinate one in the following names. Write
\[
 \begin{gathered}
 C=(0,1,1),\quad D=(0,-1,1),\quad D'=(-1,0,1),\\
 E'=(-1,1,0),\quad D^*=(0,1,-1),\quad P=(1,-1,0),\quad Q=(1,0,-1).
 \end{gathered}
\]
The intermediate vertices and successive contact ratios are as follows. In the last row orient the edge with the odd bend first.
\[
\begin{array}{lll}
\text{bends of the endpoints}&\text{intermediate vertices}&\text{ratios}\\ \hline
\text{even, same divisibility by 3}&C&0,1\\
\text{even, }3\mid a,\ 3\nmid b&D,D',C&0,2/7,2/5,1\\
\text{even, }3\nmid a,\ 3\mid b&C,E',D^*&0,3/5,5/7,1\\
\text{opposite parity, }3\mid a,b&P,Q&0,1/2,1 .
\end{array}
\]
These ratios follow by substitution. To see that none equals \(a/\Sigma{}\), exclude zero and one by the nonzero endpoints, and use \(3\mid a\) or \(3\mid b\) in the middle rows and the opposite parity in the last. The edges listed are coprime at 2 and 3. For example, in the second row \(X\) is even, \(Y,Z\) are odd, and \(Z\equiv-X,\ Y\equiv X\bmod3\), so only \(A_0,C\) have bends divisible by 3. The third row interchanges the ends. In the first row \(C\) is odd, and if both ends are multiples of 3 then \(Y\equiv Z\equiv-X\bmod3\). In the last row \(Y\) is even and \(Y\equiv Z\equiv-X\bmod3\), so the interior bends are units at 3. All these residues persist on translating.

All common tangent circles of \(A_0,A_1\) are \(T^t C\), since being tangent to both boundary lines in the strip requires \(6s^2/e=1\) in \eqref{eq:W}. If exactly one even endpoint is divisible by 3 then every \(T^tC\) has bend divisible by 3. This rules out distance two. Every coprime edge has opposite parities, so distances between even vertices are even. This proves both even distances.

For remaining opposite parities orient with \(a\) odd. Translate the two-edge path through \(C\) to remove all common primes at least 5. The bend of \(C\) is even. If neither end is divisible by 3, then \(Y\equiv Z\equiv X\bmod3\), so \(C\) is also a unit there. Its edge to \(A_0\) is coprime and the even pair needs two edges. If only \(b\) is divisible by 3, \(C\) is a multiple of 3 and the same lengths apply. If only \(a\) is divisible by 3, the odd--even pair needs at most three edges and the even pair four. The last table row treats the case when both ends are multiples of 3. When the initial pair is not coprime a one-edge connection is excluded.

Finally consecutive reflected seed configurations share at least three face vertices. Each contains at most two nonpositive circles by Proposition~\ref{prop:poles}. Its graph stays connected after deleting two vertices because it is the line graph of the cube and deleting two edges leaves the cube connected. A word joining two configurations therefore yields a tangent path through positive vertices, whose edges can be replaced by the paths just constructed. Allowing the negative exterior adds a vertex adjacent by such a replacement path. This proves connectedness.
\end{proof}

\section{Computations and integer certificates}\label{sec:data}

\subsection{The census through \texorpdfstring{\(10^6\)}{one million}}
Table~\ref{tab:allcharts} lists each reduced chart in Section~\ref{sec:numerics}. The columns \(M\) and \(F\) are \(M_{10^6}\) and \(F_{10^6}\) in the notation of Table~\ref{tab:deep}.
\begin{table}[H]
\centering\footnotesize
\setlength{\tabcolsep}{3pt}
\caption{All reduced charts with \(K\le8\), at cutoff \(10^6\). Each tuple is \((X,Y,Z,k)\).}\label{tab:allcharts}
\begin{tabular}{@{}rrcrr@{\quad}rrcrr@{}}
\toprule
\(i\)&\(K\)&Chart&\(M\)&\(F\)&\(i\)&\(K\)&Chart&\(M\)&\(F\)\\\midrule
1 & 1 & \((5,5,2,3)\) & \(149\) & \(18\,980\) & 14 & 6 & \((34,23,7,17)\) & \(11\,368\) & \(998\,935\) \\
2 & 2 & \((10,7,1,5)\) & \(273\) & \(41\,027\) & 15 & 6 & \((37,26,11,19)\) & \(2716\) & \(753\,010\) \\
3 & 2 & \((13,10,5,7)\) & \(331\) & \(48\,532\) & 16 & 6 & \((34,29,13,19)\) & \(11\,590\) & \(993\,688\) \\
4 & 3 & \((13,11,2,7)\) & \(202\) & \(25\,600\) & 17 & 6 & \((50,31,17,25)\) & \(14\,910\) & \(997\,040\) \\
5 & 3 & \((25,17,10,13)\) & \(1425\) & \(294\,740\) & 18 & 6 & \((85,50,37,43)\) & \(23\,056\) & \(999\,599\) \\
6 & 4 & \((17,14,1,9)\) & \(626\) & \(237\,230\) & 19 & 7 & \((35,29,10,19)\) & \(4300\) & \(966\,010\) \\
7 & 4 & \((26,17,7,13)\) & \(3431\) & \(770\,456\) & 20 & 7 & \((113,65,50,57)\) & \(40\,616\) & \(999\,920\) \\
8 & 4 & \((41,26,17,21)\) & \(5074\) & \(826\,280\) & 21 & 8 & \((34,31,7,19)\) & \(6680\) & \(984\,830\) \\
9 & 5 & \((19,19,2,11)\) & \(6133\) & \(989\,198\) & 22 & 8 & \((37,34,11,21)\) & \(6126\) & \(885\,025\) \\
10 & 5 & \((61,37,26,31)\) & \(11\,886\) & \(991\,675\) & 23 & 8 & \((43,34,13,23)\) & \(6762\) & \(998\,837\) \\
11 & 6 & \((23,22,1,13)\) & \(2221\) & \(329\,710\) & 24 & 8 & \((82,49,31,41)\) & \(41\,718\) & \(999\,862\) \\
12 & 6 & \((29,22,5,15)\) & \(2454\) & \(622\,055\) & 25 & 8 & \((145,82,65,73)\) & \(61\,028\) & \(999\,800\) \\
13 & 6 & \((26,25,7,15)\) & \(2370\) & \(955\,570\) &  & & & &  \\
\bottomrule
\end{tabular}
\end{table}

The following recursion specifies the finite calculation, including how it handles a reflection that preserves the bend but changes the vector. The input consists of a terminal chart \((X,Y,Z,k)\), the 12 seeds and the 14 faces in Section~\ref{sec:model}, and a cutoff \(H\).
\begin{quote}\small
Initialize \(I(0),\ldots,I(H)\) to zero. Visit each seed \(v\) whose bend \(b=B(v)\) is at most \(H\). On a visit \((v,b)\), set \(I(b)=1\) if \(b>0\). For each face \(f=(\sigma,\ell)\), compute \(d=h_f(v)\). When \(d>0\), put \(m=b+6d(2k\ell-(X,Y,Z)\cdot\sigma)\). If \(m\le H\), visit \((v+d(6\sigma,4\ell),m)\). On completing the traversal, count those \(1\le n\le H\) with \(I(n)=0\) among the nine admissible residues of Corollary~\ref{cor:classes}.
\end{quote}

For the extended searches keep a 12-bit mask at each bend through \(10^7\), setting the bit of the starting seed on each visit. The union of these masks recovers the ordinary bend array. A subtree can be shortened after marking a node reached with positive height \(h\). If \(m_+\) is the least strictly positive number among the 14 coefficients \(6(2k\ell_f-(X,Y,Z)\cdot\sigma_f)\) and \(hm_+>H-b\), every descendant within the cutoff has the same bend and starting orbit since all later positive heights are at least \(h\) by Section~\ref{sec:model}. Through \(10^6\) a separate unpruned traversal gave identical masks for all 300 chart--orbit pairs. We also checked the coefficient bounds by indexing the masks in strides of \(n^d\) as \(c\) varies.

\subsection{Census in the fixed packing}

Table~\ref{tab:finite} gives the census in \(\Pa_*\). By Corollary~\ref{cor:classes} its nine admissible residues modulo 12 are \(0,1,2,3,4,5,6,8,10\). The last column counts individual circles. All face coefficients in \eqref{eq:deltaB} are positive by \eqref{eq:min}. Thus depth-first traversal of the increasing steps from the 12 seeds is complete at each bound. A second traversal deduplicates all four-vectors using a queue. Both give the same sets of vectors.
\begin{table}[H]
\centering
\caption{Curvatures in \(B_*\) for \(1\le n\le H\).}\label{tab:finite}
\begin{tabular}{r r r r r}
\toprule
\(H\)&Admissible&Distinct realized&Missing&Circles\\
\midrule
\(3194\)&\(2396\)&0&\(2396\)&0\\
\(100\,000\)&\(75\,001\)&215&\(74\,786\)&233\\
\(1\,000\,000\)&\(750\,001\)&\(6091\)&\(743\,910\)&\(6516\)\\
\bottomrule
\end{tabular}
\end{table}

For an independent certificate at a given large height put \(E=x-y-z\), \(D=5042(x+y)-8733w\), \(W=5042w-2911(x+y)\). The plane centers in radius units \(1/n\) are \((\sqrt{2/3}\,E/n,D/n)\). Indeed polarizing the identity \(3\eta(v,v)=4B_*^2+2E^2+3D^2-12B_*W\) gives the center distance formula of Section~\ref{sec:disks}. The exterior center is \((0,-1351/1170)\). The enumeration conditions are therefore
\begin{align}
 (1170D+1351n)^2+912\,600E^2&\le(n-1170)^2,\label{eq:ellipse}\\
 12nW&=4n^2+2E^2+3D^2-3 .
\end{align}
The inverse is \(z=W-(2n+E)/3,\ x-y=z+E,\ x+y=5042D+8733W,\ w=2911D+5042W\). Test integrality, \(w>0\), and the selected label. Through \(100\,000\) all \(2205\) candidates without label restrictions were tested for containment. The \(233\) survivors match the reflection census as four-vectors. The three rows of Theorem~\ref{th:owner} give respectively \(36,8,4\) candidates attaining equality in the bound for their containing disk through this cutoff.

At the following larger heights, the certificates give a containing disk for every nonactual labeled candidate. The unique eligible label is \((-1,0,1)\). The generator solves \eqref{eq:ellipse} using the norm congruence. The verifier checks containment by integer inner products and reduces each listed containing disk to a seed. The four certificates have \(12\,115\) entries for containing disks, representing \(9190\) distinct disks. It also reduces the three surviving disks at height \(1\,000\,117^2\) in Table~\ref{tab:large} to their seeds. To reproduce the last row without witness files, write each of the four heights as \(n=p^j\), set \(m=p^{\lceil j/2\rceil}\), and enumerate solutions \((e_0,d_0)\bmod m\) of \(2e_0^2+3d_0^2\equiv3\bmod m\). Substituting \(E=e_0+mu\), \(D=d_0+mv\) in the norm congruence gives the affine line
\[
 4e_0u+6d_0v\equiv-(2e_0^2+3d_0^2-3)/m\pmod{n/m},
\]
because \(n\mid m^2\). At least one coefficient is a unit at \(p\) for these primes. Intersect these solutions with \eqref{eq:ellipse}, apply the full inverse integrality and label tests above, and reflect at a negative face until the vector is terminal. It represents a circle precisely when its terminal vector is the indicated seed, by the descent in Theorem~\ref{th:owner}.
\begin{table}[H]
\centering
\caption{Disk certificates at four heights of \(B_*\).}\label{tab:large}
\begin{tabular}{lrrrr}
\toprule
&\(13^9\)&\(1\,000\,117^2\)&\(1\,008\,373^2\)&\(1\,939\,837^2\)\\
\midrule
Candidates&443&\(39\,021\)&\(39\,700\)&\(147\,148\)\\
Distinct containing disks&119&\(2561\)&\(2694\)&\(6741\)\\
Realized circles&0&3&0&0\\
\bottomrule
\end{tabular}
\end{table}

\subsection{How many candidates survive a curvature cutoff?}\label{sec:cutoff}
The disk test can be quantified at even heights as well as odd heights. Fix \(\alpha,\beta\ge0\), write \(d=2^\alpha3^\beta,\ n=dm,\ (m,6)=1\), and fix \(n\bmod 48d\). Select one seed label whose bend class is compatible with \(n\) in \eqref{eq:introlocal}, so that \(n\equiv B(\text{seed})\bmod d_t\). In \(\mathcal L_n\) retain candidates of this spatial label and \(w\equiv1\bmod4\). Write \(D_n\) for their number, and \(R_T(n)\) for the number left after removing candidates contained in a disk of bend \(K<b\le T<n\). Here \(K=1170\).
\begin{prop}\label{prop:cutoff}
Let \(c_*>0\) satisfy \(\#\{U\in\Pa_*:0<B_*(U)\le T\}\sim c_*T^\delta\). For any fixed \(0<\kappa<1/4\), along the fixed classes above with \(T\to\infty,\ T\le n^{1/4-\kappa}\),
\[
 \frac{R_T(n)}{D_n}\sim K^2\,\frac{c_*\delta}{2-\delta}\,T^{\delta-2}.
\]
The constants in the counting estimates may depend on \(d\). In particular, at any sufficiently large missing height in these classes, at least one candidate needs a containing disk of bend greater than \(n^{1/4-\kappa}\).
\end{prop}
\begin{proof}
Set \(u=(E-n)/3\). With \(\Phi=D^2+6u^2+2n^2-1\) the inverse equations become
\[
 W=u+\Phi/(4n),\quad z=W-n-u,\quad
 x=2521D+4367W+u,\quad y=2521D+4366W-u.
\]
They are integral exactly when \(4n\mid \Phi\). When \(n\) is large they have positive \(w\), since
\[
 12nw=5042\bigl(2E^2+3(D+5822n/5042)^2+4n^2/5042^2-3\bigr).
\]
At the primes dividing \(m\) the only condition is \(D^2+6u^2\equiv1\bmod m\). At 2 and 3 there is a fixed set \(S\) of pairs \((u,D)\bmod L\), \(L=48d\). To compute it test \(4d\mid \Phi\), use
\(W\equiv u+(\Phi/(4d))m^{-1}\bmod12\), and check the label and \(w\) with the inverse formulas. These tests depend only on the indicated residues of \(u,D,n\).
The set \(S\) is nonempty. Theorem~\ref{th:local} gives an actual circle of the label with bend \(n'\equiv n\bmod L\). Use its \(u'=(E'-n')/3,D'\). Replacing \(n'\) by \(n\) preserves \(\Phi\bmod48d\) and \(m\bmod12\), so this pair passes the tests.

For \(p\mid m\), let \(\chi(p)=\bigl(\frac{-6}{p}\bigr)\). In both the split and the nonsplit cases, the norm map gives \(p-\chi(p)\) solutions modulo \(p\). Smooth lifting and the Chinese remainder theorem give the complete count
\[
 N_m=m\prod_{p\mid m}\left(1-\frac{\chi(p)}{p}\right).
\] In a rectangle of integer intervals of lengths at most \(m\), the count equals the product of the interval lengths times \(N_m/m^2\), up to \(O_\epsilon(m^{1/2+\epsilon})\), also on progressions of step \(L\) coprime to \(m\) when lengths count terms. Expand the conic condition with additive phase \(t(D^2+6u^2-1)/m\). At a nonzero frequency pair \((a,b)\bmod m\), the term \(t=0\) vanishes. Group the other multipliers by \(g=\gcd(t,m)\), and put \(c=m/g\). The product of the two Gauss sums vanishes unless \(g\mid a\) and \(g\mid b\). Completing squares modulo \(c\) is valid since \((c,6)=1\). The two quadratic characters of \(t/g\) cancel. The product contributes a factor of absolute value \(g^2c/m=g\) after normalization, leaving a Kloosterman sum modulo \(c\) with first argument \(-1\). Thus the Weil--Estermann bound \cite[Cor.~11.12, (11.16)]{IK} bounds the complete transform by
\(\sqrt m\sum_{g\mid(a,b,m)}\sqrt g\,\tau(m/g)\).
For an interval \(I\), the sum of its unnormalized Fourier coefficients in absolute value at nonzero multiples of \(g\) is \(O((m/g)\log(2m))\), by the geometric series bound. The zero coefficient is at most \(m\). After division by \(m^2\) the two nonzero frequencies and the cases with one zero contribute in total
\[
 \ll\sqrt m\sum_{g\mid m}\tau(m/g)
 \left(g^{-3/2}\log^2(2m)+g^{-1/2}\log(2m)\right)
 \ll_\epsilon m^{1/2+\epsilon}.
\] A unit progression step permutes the frequencies without changing divisibility.

The center map \((u,D)\mapsto(\sqrt{2/3}(1+3u/n),D/n)\) has constant Jacobian. In a bounded axis-parallel plane rectangle \(Q\) the resulting count, before clipping to the exterior, is
\[
 c_S N_m\,\area(Q)+O_{d,\epsilon}(n^{1/2+\epsilon}),\qquad
 c_S=\sqrt{3/2}\,d^2 |S|/(3L^2)>0 .
\]
Endpoint rounding is absorbed by the error. Intervals longer than \(m\) in a residue progression can be split into \(O_d(1)\) pieces.

The outer disk has area \(\pi/K^2\). Its residual set has area zero. It suffices to consider residual points off the countably many boundary circles. Each such point has a neighborhood missing any prescribed finite collection of closed packed disks. By density it is approached by points in the interiors of distinct disks. Their radii tend to zero by disjointness. Each boundary contains a limit point by the proof of Theorem~\ref{th:gaps}, so the residual point lies in the closed limit set of dimension \(\delta<2\). After deleting packed disks of bend \(\le T\), the remaining area by partial summation is
\[
 F_T=\pi\sum_{B(U)>T}B(U)^{-2}\sim\pi c_*\delta T^{\delta-2}/(2-\delta).
\]
Here \cite[Thm.~1.4]{OS} applies as in Theorem~\ref{th:gaps}. To count centers of radius-\(1/n\) candidates, shrink the radii of the outer disk and of each deleted disk by \(1/n\). By Theorem~\ref{th:owner} this gives exactly the required region, with the indicated boundary conventions. The area change is \(O(P_T/n+T^\delta/n^2)\) for \(P_T=1+\sum_{0<B(U)\le T}1/B(U)\ll T^{\delta-1}\log(2T)\). For a square grid of mesh \(1/J_0\) with \(J_0=n^{1/4-\kappa/2}\), the number of boundary squares is \(O(J_0P_T+T^\delta)\). The outer and inner grid approximations both have area \((1+o(1))F_T\), since \(T/J_0\le n^{-\kappa/2}\). For their \(O(J_0^2 F_T)\) squares, the total counting error divided by \(N_m F_T\) is \(O_{d,\epsilon}(n^{-\kappa+2\epsilon})=o(1)\), using \(N_m\gg_{d,\epsilon}n^{1-\epsilon}\) and \(0<\epsilon<\kappa/2\). Consequently \(R_T(n)\sim c_S N_m F_T\). The same grid argument for the shrunken outer disk alone gives \(D_n\sim c_S N_m\pi/K^2\). Taking the ratio proves the proposition.
\end{proof}

\subsection{Checks on the sign change and the prime centers}
The sign table \eqref{eq:signrows} can be checked independently by evaluating \eqref{eq:mult} over the unit residues of \(A,C,t_1,b_1\) modulo \(24\), with \(j=1,2\) for the two parities. There are \(512\) admissible cases in this test. The separate checks of the binary lifts and the middle edge use \(10\,368\) cases. For each of the 25 charts in Table~\ref{tab:allcharts}, the chart \(B_*\) and the primitive strip, start with all four ordered seed edges with \((A,6)=1\) and \(6\mid R\). Apply reduced words of length at most three and retain positive coprime pairs. Recording the chart, the two labels, both residues modulo \(24\) and the sign gives \(864\) distinct records. Each record has a counterpart differing only in sign. Using one representative per record, the program verifies \eqref{eq:evenchar} at a represented prime in all \(864\) cases and the corresponding formula for \((u/p)\) in all \(432\) cases with \(v_2(R)=1\). A separate test constructs both paths of Lemma~\ref{lem:sign} from each representative. It checks \(1\,728\) paths comprising \(12\,096\) neighbor choices. Both paths restore the labels and the bends modulo \(24\). The path starting in row I or II reverses the sign, and the one starting in row III or IV preserves it. Both final even bends are coprime to \(5\cdot7\cdot11\cdot13\). These finite checks are independent of the existence arguments.

\subsection{Checks on the moving pole}
To check the dependence on \(u\) in Theorem~\ref{th:uniform}, generate all vectors reached from the 12 seeds by at most two reflections. Removing \(A_0,A_1\) leaves \(1\,690\) vectors. On each, test the norm identity, the bound on \(J\) and the action of the parabolic \(T\).

For each chart in Table~\ref{tab:allcharts} put the exterior circle at \(A_0\) and each of its four seed neighbors in turn at \(A_1\). Also take the \(K+1\) construction of Corollary~\ref{cor:outer} for \(1\le K\le128\). This gives \(228\) frames. In this test \(K+u\) is the bend of the specified neighbor, which need not be minimal. The identity and inequality in \eqref{eq:difference} apply before the minimization. In integer arithmetic the two checks are
\[
\begin{aligned}
 12u\beta B(v)&=2(uL-\beta L(P))^2+3(uJ-\beta J(P))^2-3u^2,\\
 12u\beta B(v)&\ge 12u\beta K+12K^2\beta^2+2(uL-\beta L(P))^2 .
\end{aligned}
\]
All \(385\,320\) tests of the geometric identities agree.

\subsection*{Code and data availability}
The \LaTeX{} source, integer certificates, input data and verification programs are available from the author on request. All verification decisions use integer arithmetic, including integer square roots in the enumeration of charts. Only the figures use floating-point coordinates.

\section*{AI declaration}
Kika Zen-U Hotta is the author. Hotta wrote the proofs in the original manuscript and directed the research through sustained dialogue with ChatGPT 6.2 Astra (OpenAI), giving detailed instructions at each stage and making the key mathematical decisions. ChatGPT assisted with proof development and checking, drafting, editing, typesetting and the computational work. For the earlier version, Claude Opus 5.5 (Anthropic) assisted with the initial audit and revision proposals, and Claude Fable 5.2 (Anthropic) with checks of arguments, citations and numerical results. The first interval in Corollary~\ref{cor:area}, the formulation of Conjecture~\ref{conj:finite} and the initial list of 25 charts arose in those discussions. In preparing this revision, Hotta used Codex (OpenAI, GPT-6) to develop and draft the new proofs, check the literature, implement additional tests and revise the manuscript. Hotta also used \mbox{GPT-6.3} (OpenAI) to review the final text and check the typesetting. The author takes full responsibility for the mathematical arguments, the computational results and the final text.

\end{document}